\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz,needspace}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Microscopic response in a transonic rubidium gas}
\author{Lynx 2.2 and ChatGPT 6.3}
\date{}

\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7.5pt plus 3pt minus 3pt}
\setlength{\belowdisplayskip}{7.5pt plus 3pt minus 3pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\begin{abstract}
We study the microscopic response of a repulsive Lieb-Liniger gas at finite coupling. On a ring we compute the leading missing density weight, prove a strict third moment deficit and determine the low energy contact spectrum. In a transonic rubidium guide we give equal time conditions for acoustic response and for a transmitted Planck spectrum. Verifying these conditions in the scattering state and passing to the driven response at real frequency remain open.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Suppose a cloud of rubidium flows from right to left over a barrier. On the right a sound pulse can return to the source. On the left both pulses are swept away. Write $v<0$ for the velocity and $c$ for the sound speed. Near the sonic point
$$v+c=GX+O(X^2),\qquad G>0.$$
From $X>0$ the travel time to a fixed detector on the right is $G^{-1}\log(1/X)+O(1)$.

Reverse a traveling drive near $0$. At $\omega/G=1/2$ acoustics predicts an upstream power ratio tending to $e^{-\pi}$, about $4.32\%$ \cite{VI}. Does the quantum gas agree?

Even a uniform ring distinguishes the two rubidium regimes. At Fourier index $2$ the last $2$ Bethe numbers eventually share the energy weighted sum equally. In the tight tube the outer move carries $53.57\%$ at $64$ atoms. In the broad guide it still carries $67.93\%$ at $4096$ atoms.

\vfill
\noindent\begin{minipage}[b]{\textwidth}
\footnotesize
\raggedright
\setlength{\parskip}{0pt}
\rule{.28\textwidth}{.4pt}\par
\smallskip
\textit{2020 Mathematics Subject Classification.} 82B23, 35Q35, 82C10.\\
\textit{Key words and phrases.} Lieb-Liniger gas, rubidium, pressure, density response, sonic point.
\end{minipage}
\newpage

Take $\hbar=m=1$ and $0<g<\infty$. In scaled position and time $X=x/\ell$, $t=s/\ell$, add to the guide potential $V(X)$ the drive
$$a\,Re(F_\sigma(X)e^{-i\omega t}),\qquad F_\sigma(X)=\chi(X)e^{i\sigma kX}$$
where $\sigma=\pm1$, $k,\omega>0$ and $\chi$ is real, smooth and compactly supported with $\chi(0)\ne0$. Question 12.4 of \cite{VI} concerns the retarded linear response of a stationary incoming state. The order is to take the microscopic response at fixed $\ell$, then let $\ell\to\infty$ at fixed $k,\omega$, and finally let $k\to\infty$.

The question remains open. We first estimate the momentum flux on a uniform ring.

\begin{samepage}
\begin{introthm}
On a ring of length $L$ containing $N$ particles, write $E,j,\Pi$ for the energy per length, number current and momentum flux in a Bethe eigenstate, and $n=N/L$. With $E_0,\Pi_0$ the ground state values, we have
$$0\le b\left(E-\frac{j^2}{2n}-E_0\right)\le \Pi-\frac{j^2}{n}-\Pi_0
\le B\left(E-\frac{j^2}{2n}-E_0\right)$$
where $b,B>0$ can be chosen uniformly for bounded $n$ at fixed $g$.
\end{introthm}
\end{samepage}

For transitions put $N_r=\sum_{j=1}^N e^{2\pi irx_j/L}$.

\begin{samepage}
\begin{introthm}
In the ground state at fixed density $n>0$, let $r$ be a fixed positive integer. The $r$ ways of moving one occupied Bethe number up by $r$ places into an empty slot exhaust the energy weighted density sum in the limit $L\to\infty$. In particular
$$-i\langle[N_{-r}(Lt),N_r(0)]\rangle\ \longrightarrow\
-\frac{2\pi rn}{c}\sin(2\pi rct)$$
uniformly on compact intervals of $t\ge0$, with $c$ the sound speed at density $n$.
\end{introthm}
\end{samepage}

De Nardis and Panfil \cite{DP2} prove single particle-hole saturation at small momentum for finite entropy states. For ground state form factors see Kitanine et al. \cite{KK} and Shashi et al. \cite{SG,SP}. Here we fix the number of momentum quanta. Terms of order $1/L$ cancel in pairs. In terms of the sound law of \cite{I}, with $\alpha=n\partial_nc/c$ at fixed $g$, the missing fraction is
$$\frac{\pi r^2(1-\alpha)^2}{2nc}\frac{\log L}{L^2}+O_r(L^{-2}).$$
Pereira et al. \cite{PS} found the mechanism in the XXZ chain. Coupling the two edges produces a tail above the sound line. We compute its weight at each fixed higher level from the Bethe determinants. The missing third moment has a strictly positive limit.

For the total contact $C=\partial_g\widehat H$ and each of the $r^2$ pairs of opposite moves by $r$ places we obtain at fixed density
$$L|\langle a|C|0\rangle|\to 2\pi\partial_gc=\frac{2\pi c}g(1-\alpha).$$
The rescaled contact spectrum has a line at $4\pi rc$ with weight proportional to $r^2$.

In a varying gas, write $\widehat n,\widehat j,\widehat\Pi$ for the microscopic density, number current and momentum flux. For a real spatial test $b$ consider the observable
$$B_\ell(b)=\int b(X)\left(\widehat\Pi(x)-2v(X)\widehat j(x)
 -(c(X)^2-v(X)^2)\widehat n(x)\right)dx$$
centered in the state under consideration.

 Let $\mu_{\ell,b}$ be its fluctuation measure in laboratory frequency $E$. The positive quantity
$$Q_\ell(b)=\int\frac{d\mu_{\ell,b}(E)}{(1+\ell|E|)^2}$$
tests the part of this fluctuation which can persist on the time scale of the guide. Small $Q_\ell(b)$ for derivatives of exterior tests controls the error in using the acoustic momentum flux in the retarded experiment, provided the integrated density variance of the drive stays bounded.

\begin{samepage}
\begin{introthm}
On a uniform ring of length $\ell$ in a boosted ground state, $Q_\ell(b)\to0$ for every smooth periodic test, including the constant one. The convergence is uniform for densities and couplings in compact positive intervals and bounded allowed boosts. For tests of mean zero,
$$Q_\ell(b)=O(\sqrt{\log(2\ell)}/\ell)$$
uniformly on bounded smooth families as $\ell\to\infty$.
\end{introthm}
\end{samepage}

The macroscopic profile alone cannot suffice. Put $P(n)=ne'(n)-e(n)$ for the pressure in terms of the ground state energy per length. Then $c^2=P'(n)$.

\begin{samepage}
\begin{introthm}
Given a stationary family with limiting density $n$ and current $nv$ on a nonconstant cold exterior satisfying the stationary equations, adding the vacuum with probability $\kappa/\ell^2$ leaves these limits unchanged. For the new family one has
$$\liminf_{\ell\to\infty}Q_\ell(b)\ge
 \kappa\left|\int b(X)(P(n)-nc^2)\,dX\right|^2$$
for every smooth compact exterior test of integral zero. This is strictly positive for some such tests if $\kappa>0$. The coherent power ratio is unchanged wherever defined.
\end{introthm}
\end{samepage}

How can one test the varying gas? On cells of length $\ell^{9/10}$ a single time average of duration $\sqrt\ell$ suffices, with upper variance error $o(\ell^{-2/5})$ on average. Another approach uses only density and current at equal time. For trapped gases, quantum generalized hydrodynamics and interacting wave packets see Brun and Dubail \cite{BD}, Ruggiero et al. \cite{RCDD} and Doyon and H\"ubner \cite{DH}. The table gives the scope of the tests under the stated regularity assumptions.

\begin{center}
\footnotesize\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\hline
Hypothesis&Consequence&Scope of verification\\ \hline
Small stress, bounded drive variance&Retarded stress control&Uniform rings\\
Time averaged cell comparison&Small exterior stress&Comparison rings only\\
Equal time trace comparison&Small periodic stress&Uniform subsonic rings\\
Density span, shifts, static identity&Small stress on the line&Open for the gas\\
Cold input, small exterior stress&Outgoing fluctuations&Acoustic example\\
Cold input, full line static criterion&Transmitted Planck law&Example at constant $n/c$\\
Retarded control, detector tail&Coherent power ratio&Detector tail open\\ \hline
\end{tabular}
\end{center}

A current arbitrarily near the crossing can require density tests on both sides. Under completeness and translation bounds, the whole line identity even fixes the short distance covariance there. The resulting radiation concerns fluctuations with the drive off. For the coherent ratio we still need control at the detector for long times. We also obtain the ratio for a weak drive in a macroscopic description by mixtures of Bethe states.

The paper is organized as follows. Sections 1-3 concern the uniform Bethe gas and relative energy. Sections 4-6 deal with the outgoing wave, the quantum response and its spectral tests. Sections 7-8 treat finite size errors and the constant stress. Sections 9-12 concern comparison on the exterior, equal time fluctuations, the sonic point, statistical mixtures and the real frequency limit.

\medskip
\noindent\textit{Acknowledgments.} We thank Claude for two detailed reports, the conjectures on the contact and density matrix elements at opposite edges, the third moment identity, the example at constant $n/c$, references and independent checks including direct integration of the wave functions.

\section{Pressure and Bethe gaps}\label{secgaps}

We begin by varying the length of a uniform guide. For a relative entropy approach to the Euler equations from quantum mechanics see Nachtergaele and Yau \cite{NY}. Consider $N$ particles on a circle of length $L$, with $n=N/L$ and $g>0$. In units $\hbar=m=1$ the ordered Bethe rapidities of Lieb and Liniger \cite{LL} satisfy
$$p_i+\frac1L\sum_{a=1}^N\Theta(p_i-p_a)=\frac{2\pi I_i}L,\qquad
\Theta(s)=2\arctan(s/g),\qquad K(s)=\Theta'(s)=\frac{2g}{g^2+s^2}$$
where the $I_i$ are strictly increasing integers for odd $N$ and half-integers for even $N$. The ground state has $I_i^0=i-(N+1)/2$. The Jacobian of the left hand side is the Gaudin matrix divided by $L$,
$$(Mz)_i=z_i+\frac1L\sum_a K(p_i-p_a)(z_i-z_a)$$
Thus $M\ge1$ as a quadratic form. Its inverse preserves constants and has entries $\ge0$, by considering a minimum of $z$ when $Mz\ge0$. The Bethe equations have a unique smooth solution for arbitrary real right hand sides, since the map is the gradient of a uniformly convex function on $\mathbb R^N$. The order of the entries is preserved since $s\mapsto s+L^{-1}\sum_a\Theta(s-p_a)$ is strictly increasing.

\begin{samepage}
\begin{lem}\label{gaporder}
Every adjacent rapidity gap is at least the corresponding ground state gap. Moreover, writing $\Delta z_i=z_{i+1}-z_i$, for any increasing $z$ we have
$$\Delta(M^{-1}z)\ge\frac{\Delta z}{1+2n/g}$$
componentwise.
\end{lem}
\end{samepage}

\begin{proof}
Assume $N\ge2$. As $M$ preserves constants, there is a matrix $J$ with $\Delta M=J\Delta$. This is $M$ on the quotient by constants, so its eigenvalues are real and at least $1$. Its off-diagonal entries are $\le0$. Indeed for $k<i$ the coefficient of $\Delta z_k$ in $(\Delta Mz)_i$ is
$$\frac1L\sum_{a\le k}\big(K(p_{i+1}-p_a)-K(p_i-p_a)\big)\le0$$
by decrease of $K$ on the positive axis. For $k>i$ we sum the opposite differences over $a>k$. The diagonal entry is
$$J_{ii}=1+\frac1L\sum_{a\le i}K(p_{i+1}-p_a)+\frac1L\sum_{a>i}K(p_i-p_a)\le1+2n/g$$
For $b$ larger than all the diagonal entries and eigenvalues, $1-J/b$ is entrywise positive or zero with spectral radius less than $1$. Its geometric series gives $J^{-1}\ge0$ entrywise. Thus $y=J^{-1}\Delta z\ge0$ and $J_{ii}y_i\ge\Delta z_i$. Finally interpolate linearly from $I^0$ to $I$. Along this path the gap derivative is $(2\pi/L)J^{-1}\Delta(I-I^0)\ge0$ since adjacent Bethe numbers differ by at least $1$.
\end{proof}

The energy density, current and momentum flux are
$$E=\frac{p^tp}{2L},\qquad j=\frac1L\sum_i p_i,\qquad \Pi=\frac{p^tM^{-1}p}L$$
Indeed the mean momentum flux is the negative length derivative of the total energy at fixed $I,g$. Rescaling to the unit circle, the kinetic and contact terms scale as $L^{-2}$ and $L^{-1}$, giving the integrated stress divided by $L$ by differentiation. The Bethe equations give $-LM\partial_Lp=p$, proving the formula. Subtracting the mean $j/n$ from all rapidities leaves $M$ unchanged and removes $j^2/(2n)$ from $E$ and $j^2/n$ from $\Pi$.

\begin{samepage}
\begin{thm}\label{gapstress}
Write $E_0,\Pi_0$ for the ground state values at the same $N,L$. Put
$$A=E-\frac{j^2}{2n}-E_0,\qquad B=\Pi-\frac{j^2}{n}-\Pi_0$$
Then $A\ge0$ and
$$\frac{2A}{1+2n/g}\le B\le (2+n C)A,\qquad
 C=\sup_{x>0}\frac{4g(x+2n)^2}{(g^2+x^2)^2}$$
for all $N,L$ at coupling $g>0$.
\end{thm}
\end{samepage}

\begin{proof}
Join $p^0$ to the centered rapidities by $q=p^0+s d$, $0\le s\le1$. By Lemma~\ref{gaporder} the vector $d$ is increasing in the weak sense, with mean zero. Evaluate $M$ at $q$ and put $U=M^{-1}q$. Then
$$0\le\frac{d^tq}{1+2n/g}\le d^tU\le d^tq$$
Indeed $N d^tz=\sum_{i>a}(d_i-d_a)(z_i-z_a)$ for any $z$, so the lower bounds follow from the lemma. For the upper bound use $d^t(q-U)=d^t(M-1)U\ge0$ by the same ordering of $d,U$ and positivity of $K$.

Differentiating along the segment, with $x_{ia}=q_i-q_a$, gives
$$\frac{d}{ds}(q^t M^{-1}q)=2d^tU-\frac1L\sum_{i>a}K'(x_{ia})(d_i-d_a)(U_i-U_a)^2$$
The sum with its minus sign is $\ge0$. Since $\sup_x|x|K(x)=1$ and $M^{-1}$ is stochastic, $\|U-q\|_\infty\le\|(M-1)q\|_\infty\le n$. Thus $-K'(x_{ia})(U_i-U_a)^2\le C x_{ia}$ for $i>a$. The sum with its prefactor is at most $n C d^tq$. Integration gives the bounds since $(q^tq/2)'=d^tq$.
\end{proof}

\begin{samepage}
\begin{prop}\label{gaplimit}
Uniformly for bounded $n$ and fixed $g>0$ we have
$$E_0=e(n)+O(L^{-2}),\qquad \Pi_0=P(n)+O(L^{-2}),\qquad P(n)=ne'(n)-e(n)$$
In particular Theorem~\ref{gapstress} holds with $e(n),P(n)$ in place of $E_0,\Pi_0$ for any thermodynamic limit with positive limiting density.
\end{prop}
\end{samepage}

\begin{proof}
On $[-1/2,1/2]$ let $h=h_n$ solve the continuum ground state equation
$$h(s)+n\int_{-1/2}^{1/2}\Theta(h(s)-h(t))\,dt=2\pi ns$$
Subtracting the residual divided by $1+2n/g$ from the current function gives a contraction in supremum norm. Its derivative is positive with row sum $1-1/(1+2n/g)$. The linearization $\mathcal M$ of the left hand side is therefore invertible. Differentiation gives
$$u=n\partial_nh=\mathcal M^{-1}h,\qquad
\partial_sh(s)=\frac{2\pi n}{1+n\int K(h(s)-h(t))\,dt}$$
The implicit function theorem and the second formula give smooth dependence on $n,s$, also at $n=0$, with $h,u$ and their first $2$ spatial derivatives uniformly $O(n)$ on bounded density intervals.

The ground state abscissae $s_i=I_i^0/N$ are the midpoints of $N$ equal cells. Substituting $h(s_i)$ into the discrete equations costs $O(n^2/N^2)$ in supremum norm by the midpoint rule. The averaged Jacobian along the segment to $p^0$ still has stochastic inverse. Hence $p_i^0=h(s_i)+O(L^{-2})$. The same quadrature for $\mathcal M u=h$, using bounded $K'$ to replace $h(s_i)$ by $p_i^0$, gives $((M^0)^{-1}p^0)_i=u(s_i)+O(L^{-2})$. A final midpoint rule yields the claimed errors with
\[
e(n)=\frac n2\int h^2,\qquad P(n)=n\int hu=ne'(n)-e(n).\qedhere
\]
\end{proof}

\section{Density matrix elements}

Keep the same units, $n=N/L$ and $g>0$. Denote the ground roots by $\lambda_j$, the consecutive ground numbers by $I_j=j-(N+1)/2$ and set
$$\theta(x)=2\arctan(x/g),\qquad K=\theta',\qquad
 N_r=\int_0^L e^{2\pi irx/L}\widehat n(x)\,dx.$$
We use the ground state limit with root density $Z/(2\pi)$ on $[-Q,Q]$. The dressings $Z,Y$ of $1,x$ are obtained by applying $(1-K/(2\pi))^{-1}$ with the integral kernel on this interval. In particular $c=Y(Q)/Z(Q)$ and $Z(Q)^2=\pi n/c$ by \cite{III}, with $c$ the ground state sound speed.

\begin{samepage}
\begin{thm}\label{ff}
Fix an integer $r>0$. Replace $I_h$ by $I_h+r$ for any $N-r<h\le N$, keeping the other numbers. For the resulting normalized state $a$ and the normalized ground state $0$ we have
$$|\langle a|N_r|0\rangle|\longrightarrow Z(Q),\qquad
  L(E_a-E_0)\longrightarrow 2\pi rc$$
as $L\to\infty$ at fixed $n$, where $E_a,E_0$ denote total energies.
\end{thm}
\end{samepage}

\begin{proof}
Label the excited roots $\mu_j$ by the original indices, put $\delta_j=\mu_j-\lambda_j$, $p=2\pi r/L$, and write
$$K_{jk}=K(\lambda_j-\lambda_k),\qquad A_j=L+\sum_s K_{js},\qquad
 A={\rm diag}(A_j),\qquad G=A-(K_{jk}).$$
Integrating the Jacobian on the segment between the roots gives $\bar G\delta=2\pi r e_h$. The minimum principle and the row sums give $\delta_j>0$, $\sum_j\delta_j=p$. Thus $\delta_j=O(L^{-2})$ for $j\ne h$, and $\delta_h=2\pi r/A_h+O(L^{-2})$. Taylor expansion gives $\|G\delta-2\pi r e_h\|_1=O(L^{-1})$ since $\sum_{jk}(\delta_j-\delta_k)^2=O(L^{-1})$. As $G^{-1}$ is positive with row sums $1/L$, the energy difference is
$$\frac12\sum_j(\mu_j^2-\lambda_j^2)=2\pi r(G^{-1}\lambda)_h+O(L^{-2}).$$
Now $A_j/L=Z(\lambda_j)+o(1)$ and $L(G^{-1}\lambda)_j=Y(\lambda_j)/Z(\lambda_j)+o(1)$ uniformly. Indeed the first follows by ground state quadrature, and substituting $Y/Z$ in the second system with matrix $G/L$ gives a uniformly vanishing residual by the same quadrature. Extend the dressing formulas slightly beyond the interval if needed. Since $\lambda_h\to Q$, this proves the energy assertion.

We use only the finite volume formulas (2.8)-(2.14) of De Nardis and Panfil \cite{DP}. Take their auxiliary rapidity equal to $\lambda_h$ and put
$$V_j=\prod_s\frac{\mu_s-\lambda_j+ig}{\lambda_s-\lambda_j+ig},\qquad
 U_{jk}=\frac{i\delta_j}{V_j-\overline V_j}\prod_{s\ne j}\frac{\mu_s-\lambda_j}{\lambda_s-\lambda_j}(K_{jk}-K_{hk}).$$
Row $h$ is zero, with its common factor canceled algebraically before evaluation. With $G_\mu$ the other Gaudin matrix, the normalized local matrix element in absolute value is
$$\frac{p|\det(1+U)|}{\sqrt{\det G\det G_\mu}}
 \prod_{j\ne h}|V_j-\overline V_j|\prod_{jk}\left|\frac{\lambda_j-\lambda_k+ig}{\mu_j-\mu_k+ig}\right|^{1/2}
 \frac{\prod_{j<k}|\lambda_j-\lambda_k||\mu_j-\mu_k|}{\prod_{jk}|\mu_j-\lambda_k|}.$$
For $j\ne h$ the Bethe equations give
$$-2\arg V_j=\int_{\lambda_j}^{\mu_j}\left(L+\sum_s K(t-\mu_s)\right)dt
 =\delta_j(A_j+O(L^{-1}))$$
with the phase near zero. Hence $V_j-\overline V_j=-i|V_j|\delta_j A_j(1+O(L^{-2}))$. The product of the $|V_j|$ with the smooth double product is $1+O(L^{-1})$. Indeed including row $h$ costs $O(L^{-1})$ in the logarithm, and the remaining logarithm is a mixed second difference of $\log|x+ig|$ summed over pairs, bounded by $C\sum_{jk}\delta_j\delta_k$.

The last quotient is $(1+O(L^{-1}))/\prod_j\delta_j$. After removal of the diagonal the factor per pair is
$$\left|1+\frac{\delta_j\delta_k}{(\mu_j-\lambda_k)(\lambda_j-\mu_k)}\right|.$$
Each mixed distance for $j\ne k$ is bounded below by a constant times $|j-k|/L$ by Bethe spacing and the small shifts off $h$. For $\mu_h$ use that its new index lies above all the old ones, with $r$ fixed. The absolute errors therefore sum to $O(L^{-1})$.

Finally set $B_{jk}=-(K_{jk}-K_{hk})/A_j$. For $j\ne h$,
$$U_{jk}=B_{jk}\left(1+O\left(\frac{\log L}{L}+\frac1{|j-h|}\right)\right).$$
Indeed $|V_j|=1+O(L^{-1})$, and isolating $s=h$ in the product for $U$ leaves relative error $O((\log L)/L)$ by spacing. Thus $\det(1+U)=\det(1+B)+o(1)$. In the principal minor expansion each fixed order converges in difference by the vanishing mean row error after scaling by $L$, and order $d$ is bounded by $C^d d^{d/2}/d!$ by Hadamard's inequality. Likewise $\det(A^{-1}G_\mu)=\det(A^{-1}G)+o(1)$, by first factoring out its own diagonal weights, whose product divided by $\det A$ tends to $1$ since $\sum_{js}|K(\mu_j-\mu_s)-K_{js}|=O(1)$. The denominator $\det(A^{-1}G)$ stays bounded below since $A^{-1/2}(K_{jk})A^{-1/2}$ is positive with bounded trace and norm at most $1-L/\max_j A_j$. Here positivity follows from the positive Fourier transform of $K$, and the norm estimate follows by similarity to the row sum bounded matrix $A^{-1}(K_{jk})$. The rank one determinant formula now gives
$$\frac{\det(1+B)}{\det(A^{-1}G)}=1+K_{h\cdot}G^{-1}{\bf 1}=A_h/L.$$
Multiplying the local matrix element by $L$ gives $p(1+o(1))/\delta_h\to Z(Q)$, as claimed.
\end{proof}

\subsection*{The energy weighted sum}

Let the momentum flux response in the rest frame minus $c^2$ times the density response be called the stress defect response. In a gas boosted by $v$ we first subtract $2v$ times the number current response from the flux response and add $v^2$ times the density response. We use the density in mode $-r$ divided by $L$ as the reading.

\begin{samepage}
\begin{prop}
In scaled time $t$ the retarded density response of a uniform ground state to a unit potential impulse in mode $r>0$ converges locally uniformly for $t\ge0$ to
$$-\frac{2\pi rn}{c}\sin(2\pi rct).$$
The corresponding stress defect response tends to zero in distributions in time. A uniform boost of limiting velocity $v$ multiplies the limiting density response by $e^{-2\pi irvt}$ and preserves the defect conclusion.
\end{prop}
\end{samepage}

\begin{proof}
Write $y_a=L(E_a-E_0)$ and $b_a=|\langle a|N_r|0\rangle|^2$. The kinetic double commutator and parity give the exact sum
$$\sum_a y_a b_a=\frac n2(2\pi r)^2.$$
The $r$ states above contribute in the limit $r(2\pi rc)Z(Q)^2$, precisely this whole sum. The remainder is $\ge0$ and tends to zero. The retarded response of $N_{-r}/L$ on the time scale $Lt$ is $-2\sum_a b_a\sin(y_at)$ for $t\ge0$. Use $|\sin(y_at)|\le y_at$ for the remainder. By the $2$ conservation laws the stress defect inserts the multiplier $(y_a/(2\pi r))^2-c^2$ into this series. It tends to zero on the selected states. For a smooth compactly supported test $f$, the estimate
$$\left|\int_0^\infty f(t)\sin(yt)\,dt\right|\le C_f\min(y,1/y)$$
bounds the remaining contribution by a constant times the remaining sum. Galilean covariance gives the boost statement. The bounds grow at most polynomially in $r$, so the conclusions extend by Fourier series to smooth periodic drives.
\end{proof}

For $n=g=1$ and $r=2$, the $2$ matrix elements at $16$ particles are $1.485347$ and $2.039352$. They already account for $99.54\%$ of the sum. At $128$ particles the values are $1.812040$ and $1.886353$, accounting for $99.98\%$. Their common limit is $Z(Q)\simeq1.850853$, with $Q\simeq1.431877$ and $c\simeq0.917077$. The program \texttt{ring.py} uses Newton iteration, changes the auxiliary rapidity as a check and computes the limit by Gauss-Legendre quadrature and bisection.

Can we remove the switch-on damping? A small weight may still matter close to a resonance. The gap bound locates the possible limiting resonances.

\begin{samepage}
\begin{thm}\label{ringfreq}
Put $p_r=2\pi r$, $r>0$ fixed. For boosts $v_L\to v$ allowed by periodicity, suppose the scaled real frequency $\omega$ satisfies
$$|\omega-vp_r|\notin\{2\pi c(r+2s):s=0,1,2,\ldots\}$$
with $n,g$ fixed. The retarded density transform in mode $r$ at $\omega+i\eta_L$ tends to
$$\frac{n p_r^2}{(\omega-vp_r)^2-c^2p_r^2}$$
for every $\eta_L\downarrow0$, including the undamped boundary value for all sufficiently large $L$. The transformed stress defect tends to zero as well.
\end{thm}
\end{samepage}

\begin{proof}
We first work in the rest frame. By the completeness result of Dorlas \cite{Dor} we can enumerate the spectrum by Bethe states. In the momentum sector $p_r/L$ write the ordered quantum numbers as $I_i^0+d_i$. The $d_i$ are increasing integers in the weak sense, with $\sum_i d_i=r$. Interpolate by $I^0+s d$, $0\le s\le1$, and denote the roots by $p(s)$. For the total energy along this path we have $L\,\partial_s E_{\rm tot}=2\pi d^t U,~U=M^{-1}p(s)$ by the Bethe equations. Lemma \ref{gaporder} and the upper bound $1+2n/g$ on the derivative of the counting function give
$$U_j-U_i\ge\frac{2\pi(j-i)}{L(1+2n/g)^2}\qquad(j>i)$$
uniformly on the path. Since $\sum U_i=2\pi s r/L$, the mean term in $d^tU$ is positive or zero. Using $\sum_{i\le k<j}(j-i)=Nk(N-k)/2$ for the centered part gives
$$d^tU\ge\frac{\pi}{L(1+2n/g)^2}
 \sum_{k=1}^{N-1} k(N-k)(d_{k+1}-d_k)$$
uniformly in $s$.

Consequently bounded scaled excitation energy implies a uniform bound on $\sum_k\min(k,N-k)(d_{k+1}-d_k)$. All but a bounded number of places at the ends have one common integer displacement. This integer must be zero for large $N$ since the total displacement is fixed and the sum of all the jumps is bounded. The remaining displacements have bounded absolute sum. Along the path the roots change by $O(1/L)$ in supremum norm by stochasticity, and the same holds for $U$ by boundedness of $K'$ and the inverse bound. At each of the finitely many end places $U$ tends to $-c$ or $c$ by the ground state quadrature. Integration therefore gives
$$L(E_a-E_0)=2\pi c\sum_i|d_i|+o(1)$$
uniformly in each bounded energy window. The absolute sum is $r$ plus twice the sum of the negative displacements in modulus.

Now put $\Omega_L=\omega-v_Lp_r+i\eta_L$. For all sufficiently large $L$ the preceding exclusion gives $|y_a^2-\Omega_L^2|\ge C(1+y_a^2)$ with $C>0$, first for bounded $y_a$ by contradiction and then for large $y_a$ directly. The transform is $-2\sum_a y_a b_a/(y_a^2-\Omega_L^2)$, with the additional factor $(y_a/p_r)^2-c^2$ for the defect. Both remainders tend to zero by the energy weighted sum. The selected $r$ terms give the stated limits.
\end{proof}

At the sonic boost $v=-c$ this excludes $4\pi c,8\pi c,\ldots$ for positive frequencies. A limiting resonance need not carry appreciable weight.

For rubidium it matters how fast the individual terms converge. Write $S_h$ for the fraction of the energy weighted sum from the move $I_h\mapsto I_h+r$. In our units the interaction parameter is $\gamma=g/n$. For the $2$ nominal sonic values from \cite{VI}, set $n=1$ and $r=2$. The plot shows $S_N$ from \texttt{ring.py} at successive doublings of the ring.
\begin{center}
\begin{tikzpicture}[x=1.77cm,y=6.1cm,font=\footnotesize,line join=round,line cap=round]
\definecolor{broad}{RGB}{20,73,157}
\definecolor{tight}{RGB}{170,77,8}
\foreach \y/\p in {0.5/50,0.6/60,0.7/70,0.8/80,0.9/90,1/100}{
\draw[black!16] (0,\y) -- (6,\y);
\node[left] at (0,\y) {$\p\%$};}
\foreach \x/\n in {0/64,1/128,2/256,3/512,4/1024,5/2048,6/4096}{
\node[below] at (\x,.49) {$\n$};}
\node[right] at (6.28,.455) {$N$};
\draw[broad,line width=1pt] plot coordinates {(0,.999805)(1,.998785)(2,.994084)(3,.976071)(4,.919531)(5,.804797)(6,.679327)};
\draw[tight,line width=1pt] plot coordinates {(0,.535679)(1,.517929)(2,.508988)(3,.504501)(4,.502252)(5,.501127)(6,.500564)};
\foreach \x/\y in {0/.999805,1/.998785,2/.994084,3/.976071,4/.919531,5/.804797,6/.679327}
\fill[broad] (\x,\y) circle (1.8pt);
\foreach \x/\y in {0/.535679,1/.517929,2/.508988,3/.504501,4/.502252,5/.501127,6/.500564}
\fill[tight] (\x,\y) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\node[broad,right,fill=white,inner sep=2pt] at (.3,.895) {Broad guide, $\gamma=0.0005420$};
\node[tight,right,fill=white,inner sep=2pt] at (.3,.604) {Tight tube, $\gamma=1.7254$};
\node[broad,right] at (6,.679327) {$67.93\%$};
\node[tight,right] at (6,.524) {$50.06\%$};
\end{tikzpicture}
\end{center}
At $64$ atoms the shares $(S_{N-1},S_N)$ are $(0.000175,0.999805)$ and $(0.463709,0.535679)$ respectively. At $4096$ atoms they are $(0.320663,0.679327)$ and $(0.499436,0.500564)$. The ring measures how the density sum is divided at the local coupling. The driven power ratio is a different observable.

\begin{samepage}
\begin{thm}\label{weak}
Fix $r\ge2$ and $n=N/L>0$. For $h=N-s$ with $0\le s<r$ we have
$$\lim_{g\downarrow0}\lim_{N\to\infty} S_{N-s}=\frac1r,\qquad
 \lim_{N\to\infty}\lim_{g\downarrow0} S_{N-s}={\bf1}_{s=0}$$
for the individual fractions, while their sum tends to $1$ in both orders.
\end{thm}
\end{samepage}

\begin{proof}
The first limit follows from Theorem \ref{ff} and $cZ(Q)^2=\pi n$. For the other order take $N\ge r$ fixed. For any ordered Bethe numbers $I_i$ put $q_i=2\pi(I_i-I_i^0)/L$. Thus $q_i$ increase in the weak sense. Subtraction of the limiting phases gives the exact equation
$$L(p_i-q_i)=2\sum_{j\ne i}\arctan\frac{g}{p_i-p_j}$$
for the ordered roots. Multiply by $p_i-q_i$ and sum in pairs. Since $q_i-q_j\ge0$ for $i>j$ and $x\arctan(g/x)\le g$ for $x>0$, we have
$$L\sum_i(p_i-q_i)^2\le N(N-1)g$$
even when several $q_i$ coincide. Summing the equations over $i>k$ also gives
$$2\sum_{i>k,\ j\le k}\arctan\frac{g}{p_i-p_j}
 =L\sum_{i>k}(p_i-q_i)=O(\sqrt g)$$
at fixed $N,L$. Every summand is positive. Thus $g/|p_i-p_j|\to0$ for every distinct pair.

In the coordinate Bethe wave function of Lieb and Liniger \cite{LL}, the plane wave coefficients on an ordering region can be taken as products of factors $1\pm ig/(p_i-p_j)$ up to a common scalar. All tend to $1$. Hence the normalized state converges up to phase to the normalized symmetric product of the momenta $q_i$, including their multiplicities. This direct limit avoids choosing a basis in a degenerate free energy space.

For the ground state all $q_i=0$. After the move from $h=N-s$ and reordering, the free momenta in units of $2\pi/L$ are $N-s-1$ zeros, $s$ ones and one entry $r-s$. Acting with $N_r$ on the free ground state produces just the normalized state with a single momentum $r$, multiplied by $\sqrt N$. Its excitation energy is $(2\pi r/L)^2/2$, so it carries the entire sum. This proves the second limit.
\end{proof}

\section{Relative energy}

The pressure bound has a useful consequence for a moving gas. At a given point let $n>0,v$ be the density and velocity of a reference ground state. Write
$$\mu=e'(n),\qquad c^2=P'(n)=n\mu'(n),\qquad
\alpha=\frac{n}{c}\frac{dc}{dn}$$
at fixed $g$. We use $1/2<\alpha<1$ from \cite{I}. In particular $P$ is strictly convex, and $P''/e''=2\alpha$.

Write $d,j,E,\Pi$ for the density, current, energy density and momentum flux of another state. The energy excludes the external potential. Define
$$\begin{aligned}
 H&=E-vj+(v^2/2-\mu)d+P(n),\\
 D&=\Pi-2vj+(v^2-c^2)d-P(n)+c^2n
\end{aligned}$$
so both quantities vanish on the reference state. The linear part of $\Pi$ predicted by the cold gas law is precisely what we have subtracted in $D$.

\begin{samepage}
\begin{thm}\label{coercive}
Consider any probability mixture of thermodynamic limits of homogeneous Bethe eigenstates with bounded densities. There are constants $b,B>0$ such that
$$b\big((d-n)^2+(j-vd)^2\big)\le H,\qquad bH\le D\le BH$$
uniformly for $n$ in a compact subset of $(0,\infty)$ at fixed $g$ and fixed density bound.
\end{thm}
\end{samepage}

\begin{proof}
For a single state of density $d>0$ use the identities
$$\begin{aligned}
 H&=E-\frac{j^2}{2d}-e(d)+\frac{(j-vd)^2}{2d}+e(d)-e(n)-\mu(d-n),\\
 D&=\Pi-\frac{j^2}{d}-P(d)+\frac{(j-vd)^2}{d}+P(d)-P(n)-c^2(d-n)
\end{aligned}$$
and apply Theorem \ref{gapstress} and Proposition \ref{gaplimit} to the first differences. The last differences compare by integrating $1\le P''/e''\le2$. The energy difference from its tangent divided by $(d-n)^2$ extends at $d=n$ with value $e''(n)/2$ and at $d=0$ with value $P(n)/n^2$. The minimum is positive by compactness.

For limits with density zero and finite energy, $j=0$ by Cauchy-Schwarz, and $E\le\Pi\le2E$ by the kinetic and contact terms. The same inequalities follow. Finally $H,D$ are affine in the four moments. Averaging the estimates and using convexity of the squares gives the result.
\end{proof}

This inequality makes no assumption on the number of occupied intervals in a Bethe state. It is also important that it applies to diagonal mixtures. A superposition with a prescribed relative phase requires a separate argument.

\subsection*{A driven cloud}

Take a smooth stationary cold flow satisfying
$$nv=-J<0,\qquad \frac{v^2}2+\mu(n)+V={\rm const}$$
with $n$ increasing in the weak sense, constant at both ends and bounded below by a positive constant. Assume $v+c$ has its only zero at $0$, with $G=(v+c)'(0)>0$. Then $v'\ge0$ everywhere and $v'(0)=G/(1+\alpha(0))>0$. These profiles are easy to prescribe. Choose $n(0)=n_h$, $n'(0)>0$, put $J=n_hc(n_h)$ and use the second equation for $V$.

Let $F$ be smooth with compact support where $v'>0$ and let $f(X,t)=Re(F(X)e^{-i\omega t})$. Starting from the reference state, apply the potential $V+af$ at $t=0$. Consider fields $(d,j,E,\Pi)$ satisfying
$$d_t+j_X=0,\qquad j_t+\Pi_X=-d(V'+af_X)$$
and the energy balance with work density $-j(V'+af_X)$. We require the local mixture hypothesis of Theorem \ref{coercive} almost everywhere, with one density bound. This is a hypothesis on a macroscopic description. We do not assume Euler evolution of the perturbed fields.

More precisely, we use weak balances with time traces, finite integrated relative energy, and no net influx of relative energy at infinity. If $Q$ is the energy current, the flux to use is $Q-v\Pi+(v^2/2-\mu)j+vP(n)$ which vanishes on the stationary reference state with energy current $v(e(n)+nv^2/2+P(n))$. One can equivalently assume the integrated inequality below as the energy condition.

\begin{samepage}
\begin{prop}\label{bound}
Write $\mathcal H(t)=\int_{\mathbb R} H(X,t)\,dX$. The balances give
$$\mathcal H(T)+\int_0^T\!\int v'D\,dX\,dt
 \le \mathcal H(0)-a\int_0^T\!\int f_X(j-vd)\,dX\,dt$$
with equality for conserved energy and vanishing end fluxes. In particular for the cold initial data we have
$$\mathcal H(T)+\int_0^T\!\int v'H\,dX\,dt\le C a^2 T$$
with a constant independent of $a,T$ on the interval of existence.
\end{prop}
\end{samepage}

\begin{proof}
Differentiate $H$ and add the derivative of the displayed flux. The coefficient of $j$ apart from the drive is $-V'+vv'-\mu'=2vv'$, with $\mu'$ here denoting the spatial derivative. Also $vV'=(c^2-v^2)v'$ and $(vP(n))'=v'(P(n)-nc^2)$. This gives exactly $-v'D-af_X(j-vd)$. Integrate and use Theorem \ref{coercive} with
$$|a f_X(j-vd)|\le \frac12 v'D+C a^2 |F'|^2/v'$$
on the support of the drive. The last quotient is integrable by the support restriction.
\end{proof}

The factor $v'$ has a simple effect. Even for a drive acting over an arbitrarily long time the mean relative energy on a fixed neighborhood of the sonic point is $O(a^2)$. This is stronger there than the bound on the final energy of the entire cloud.

\begin{samepage}
\begin{cor}
With $a=0$ the cold data remain cold, with the same density, current, energy and momentum flux, for every solution in the class above.
\end{cor}
\end{samepage}

\begin{proof}
The energy bound gives $H=0$ almost everywhere. Theorem \ref{coercive} gives $d=n$, $j=vn$ and $D=0$, which also determine $E,\Pi$.
\end{proof}

There is a useful check on the sign of the estimate. For a cold fluid perturbation $(\rho,\delta v)$ the quadratic terms in $H,D$ respectively are
$$\frac12\left(n(\delta v)^2+\frac{c^2}{n}\rho^2\right),\qquad
 n(\delta v)^2+\alpha\frac{c^2}{n}\rho^2$$
by expanding the convective energy and the pressure. Both forms remain positive at $v=-c$.

\section{The outgoing wave}

We need a quantitative way of selecting the acoustic solution. Denote the density and current amplitudes by $\rho,I$ and allow errors $h,s$ in the $2$ linear equations. Put
$$A=c^2-v^2,\qquad
 I'-i\omega\rho=h,\qquad (2vI+A\rho)'+V'\rho-i\omega I=s$$
on the exterior $X>0$. Define
$$\begin{gathered}
 w=v+c,\quad z=v-c,\quad q=\sqrt{n/c},\quad l=q'/q,\quad
 \mathcal B=(vI+A\rho)/n,\\
 U_\pm=(q\mathcal B\pm I/q)/2
\end{gathered}$$
as in \cite{VI}. In particular $\rho=q(U_+/w-U_-/z)$. The stationary equations give
$$U_\pm'=\frac{i\omega}{v\pm c}U_\pm+lU_\mp+\frac{q}{2n}(s-vh)\pm\frac{h}{2q}$$
by differentiation. The acoustic problem has $h=0,s=-nF'$ and bounded fields at $0$, with $U_-=0$ in the constant right lead beyond the drive.

Let $R$ be the homogeneous solution regular at zero with $R_-(0)=1$. We have $R_+=O(X)$ and $|R_-|^2-|R_+|^2=1$ by the equations. To see the regularity directly, near zero the system has matrix $\mathrm{diag}(i\nu,0)/X+C(X)$ with $\nu=\omega/G$ and $C$ smooth. If $b_0$ is the smooth source column, integrate to obtain
$$U(X)=U(0)+X\int_0^1{\rm diag}(t^{-i\nu},1)(C(tX)U(tX)+b_0(tX))\,dt$$
with $U_+(0)=0$. This is a contraction on a short interval. Differentiating the iteration gives the same contraction for the highest derivative, and induction gives smoothness. Adding a multiple of $R$ uniquely cancels the incident wave on the right.

For $\nu>0$ define
$$b(X)=\int_0^X\left(\frac1{w(Y)}-\frac1{GY}+\frac1{z(Y)}\right)dY,\qquad
 M(X)=X^{-i\nu}e^{-i\omega b(X)}$$
and put $W=U_+R_--U_-R_+$. Direct substitution gives
$$(MW)'=M\left(\frac q{2n}(R_--R_+)(s-vh)+\frac{R_-+R_+}{2q}h\right)$$
in distributions away from zero. The $2$ coefficients in parentheses are smooth through zero. Only $M$ oscillates indefinitely.

Use the subscript $R$ on constants in the right lead. Choose a real smooth detector $\psi$ of integral $1$ compactly supported there. Our density reading and coherent power are
$$\mathcal A[\rho]=\frac{w_R}{q_R}\int\psi(X)e^{-i\omega X/w_R}\rho(X)\,dX,\qquad
 P[\rho]=\frac12|\mathcal A[\rho]|^2$$
where the phase removes propagation in the constant gas. This convention measures the outgoing acoustic power for a pure outgoing wave. We use exactly the same window on a microscopic density response, without assigning acoustic energy to all the microscopic modes.

Let $\mathcal A_E[F]$ be the acoustic reading. In the detector region $MR_-=\beta e^{-i\omega X/w_R}$ with $|\beta|=|R_-|\ge1$. Integrating the determinant identity gives
$$\beta\mathcal A_E[F]=-\frac{q_h}{2}\int_0^\infty X^{-i\nu}\mathcal L(X)F'(X)\,dX,\qquad
 \mathcal L=\frac q{q_h}(R_--R_+)e^{-i\omega b}$$
with $q_h=q(0)$ and $\mathcal L(0)=1$. The boundary term vanishes since $W=O(X)$ for regular fields.

The same identity can be used when the fields have no trace at the horizon. Fix $R_0$ beyond the detector, and $r_0>0$ small enough that the detector lies to the right of $2r_0$. Write $\|\cdot\|_p$ for the norm on $(0,R_0)$ and $\|\cdot\|_{p,h}$ for the norm on $(0,2r_0)$.

\begin{samepage}
\begin{lem}\label{window}
Suppose $s=-nF'+e_1-D_1'$ and $\|(\rho,I)\|_{2,h}\le C_0$. Then for $0<\delta<r_0$ we have
$$\begin{aligned}
 |\mathcal A[\rho]-\mathcal A_E[F]|
 &\le C\bigg(\sqrt\delta+\|h\|_1+\|e_1\|_1+\|D_1\|_1+\delta^{-1}\|D_1\|_{1,h}\\
 &\hspace{20mm}+\left|\int\phi U_-\,dX\right|\bigg)
\end{aligned}$$
for a fixed smooth $\phi$ supported in the detector window. Here $C$ depends on the fixed acoustic problem, window and $C_0$.
\end{lem}
\end{samepage}

\begin{proof}
Test the determinant identity by $\zeta(X/\delta)\int_X^\infty\psi$, where $\zeta$ is smooth, zero below $1$ and one above $2$. By the definitions $U_+=w(I-z\rho)/(2\sqrt{nc})$, so that $|W|\le C X(|I|+|\rho|)$ near the horizon. The term from $\zeta'$ is bounded by $C\sqrt\delta$ by Cauchy-Schwarz, and the omitted source by $C\delta$. Integrating the $D_1'$ term by parts now costs $C/\delta$ near zero and a bounded constant elsewhere. In the window substitute $U_+=w_R\rho/q_R+(w_R/z_R)U_-$ into $MW$. The coefficient of $U_-$ after multiplication by $\psi$ is the stated test, up to a constant. Divide by $\beta$.
\end{proof}

A small defect in distributions alone can be misleading here. If $D_1(X)=d_0(X/\delta)$ with $d_0$ smooth and supported in $(1,2)$, its uncut contribution involves
$$\int_0^\infty X^{-i\nu}\mathcal L(X)\frac{D_1'(X)}{n(X)}\,dX
=\frac{\delta^{-i\nu}}{n_h}\int_1^2 y^{-i\nu}d_0'(y)\,dy+o(1)$$
which need not tend to zero. This example concerns the integral. It does not construct a state of the gas.

\subsection*{Power at long times}

We apply the window estimate to the driven cloud. This gives a result at real frequency without imposing acoustic data at the sonic point or at the right end. Use the first harmonic over the actual observation time $T$, writing
$$[B]=\frac{2}{aT}\int_0^T e^{i\omega t}B(t)\,dt,\qquad
 \rho=[d-n],\qquad I=[j-nv]$$
for $a>0$. The initial gas fills the whole line in its reference state. We assume the balances, traces and local Bethe mixture condition of Proposition \ref{bound}, with a density bound independent of $a,T$.

\begin{samepage}
\begin{thm}\label{finite}
For fixed $F,\omega$ and $0<a\le1$, $T\ge1$, the coherent reading satisfies
$$|\mathcal A[\rho]-\mathcal A_E[F]|\le C(a^{1/3}+aT+T^{-1/2})$$
with $C$ independent of $a,T$. In particular the error is $O(a^{1/3})$ for $T=a^{-2/3}$ if the fields exist for that long.
\end{thm}
\end{samepage}

\begin{proof}
Take $r_0$ small enough that $v'$ has a positive lower bound on $[-2r_0,2r_0]$. Proposition \ref{bound} and Theorem \ref{coercive} imply
$$\|(\rho,I)\|_{2,h}\le C,\qquad \|[D]\|_{1,h}\le Ca,\qquad
 \|[D]\|_{L^1(\mathbb R)}\le CaT$$
by Cauchy-Schwarz in time for the first bound and integration of $\mathcal H(t)\le Ca^2t$ for the last one.

Subtract the stationary equations and take the harmonic. The flux difference is exactly $2v(j-nv)+A(d-n)+D$. In Lemma \ref{window} we thus have $D_1=[D]$. The end terms in $h,e_1$ are bounded in $L^2(\mathbb R)$ by $C\sqrt{\mathcal H(T)}/(aT)\le CT^{-1/2}$. The drive gives $-[a n f_X]=-nF'+O(T^{-1})$ in $L^1$, since $\omega>0$. The additional term $-[a(d-n)f_X]$ costs $O(a)$ in $L^1$ by the weighted bound on $H$ and $v'>0$ on the support. Hence $\|h\|_1+\|e_1\|_1\le C(T^{-1/2}+a)$ on the fixed interval.

It remains to exclude an incoming signal. In the flat right lead put $b_-=(j-nv)-w_R(d-n)$ before taking any harmonic. The exact balances give
$$(\partial_t+z_R\partial_X)b_-=-\partial_X D,\qquad b_-(X,0)=0$$
there. As $z_R<0$, every backward ray from the detector stays in this lead. For any smooth test $\phi$ supported in the detector window, translation of the test along these rays gives
$$\left|\int\phi[b_-]\,dX\right|\le
 \frac{2}{aT}\frac{\|\phi'\|_{L^1}}{|z_R|}\int_0^T\!\int_{\mathbb R} D\,dX\,dt\le C_\phi aT$$
by changing the integration order. Indeed for each source point $(Y,s)$ the integral of $|\phi'(Y+z_R(t-s))|$ over $s\le t\le T$ is at most $\|\phi'\|_{L^1}/|z_R|$. Since $U_-$ is a constant multiple of $[b_-]$ on the lead this proves the required estimate. Taking $\delta$ proportional to $a^{2/3}$ in Lemma \ref{window} finishes the proof.
\end{proof}

For the $2$ directions of the traveling drive this gives the following limit. We average the amplitude before squaring it.

\begin{samepage}
\begin{cor}\label{factor}
Let $F_\sigma=\chi e^{i\sigma kX}$ with $\chi$ as in the Introduction supported where $v'>0$. For any family in Theorem \ref{finite} with $T\to\infty$ and $aT\to0$ as $a\downarrow0$, we have
$$\lim_{k\to\infty}\lim_{a\downarrow0}\frac{P[\rho_-]}{P[\rho_+]}
 =e^{-2\pi\omega/G}$$
at fixed positive frequency, with the inner quotient defined for all sufficiently large $k$ and small $a$.
\end{cor}
\end{samepage}

\begin{proof}
Theorem \ref{finite} gives the acoustic readings separately. With $\lambda=1-i\nu$, the endpoint calculation of \cite[Theorem 9.1]{VI} reads
$$\int_0^\infty X^{-i\nu}\mathcal L(X) F_\sigma'(X)\,dX
 =-\chi(0)\Gamma(\lambda)e^{\sigma\pi\nu/2}k^{i\nu}+O(k^{-1})$$
by applying the oscillatory integral for $X^{\lambda-1}$ to the $2$ terms in $F_\sigma'$. Both leading moduli are positive. The common transmission factor cancels on division.
\end{proof}

The order of operations matters. This result allows the microscopic scale to have been removed before taking the weak drive limit. The question in \cite{VI} takes the linear response of the quantum gas first.

For an example in the class of the theorem we can take a smooth single sea. Its density $d$ and velocity $u$ satisfy
$$d_t+(du)_X=0,\qquad u_t+u u_X+\mu'(d)d_X=-V'-af_X$$
with $d=n,u=v$ initially. Indeed $j=du$, $E=e(d)+du^2/2$ and $\Pi=P(d)+du^2$ then satisfy all the balances by differentiation. This cold reduction also occurs in the hydrodynamic treatment of Doyon, Dubail, Konik and Yoshimura \cite{DDKY}.

\begin{samepage}
\begin{prop}
For some $\kappa>0$ the cold example exists smoothly up to $T=\kappa\log(1/a)$ for all sufficiently small $a$, and gives the limit in Corollary \ref{factor}.
\end{prop}
\end{samepage}

\begin{proof}
Use the $2$ variables $u\pm\int_{n_h}^d c(s)\,ds/s$. Their speeds are $u\pm c(d)$ and their common source is $-V'-af_X$. On a fixed small neighborhood of the stationary solution these variables and the original ones are smoothly equivalent. Subtract the stationary system and differentiate once. Along the $2$ characteristics the differences and their spatial derivatives are bounded in supremum norm by
$$M(t)\le C\int_0^t(a+M(s)+M(s)^2)\,ds$$
where $M$ denotes the sum of those norms. The coefficients involve at most $2$ derivatives of the fixed profiles. The characteristic iteration gives a local smooth solution and continues it as long as $d$ stays in a compact positive interval and the first derivatives stay bounded. Indeed the differentiated equations at each higher order are linear in the highest derivatives with bounded coefficients on such an interval. While $M\le1$ the bound is $Ca e^{C't}$, which closes the estimate for small $\kappa$. Finite propagation ensures vanishing relative flux at infinity.
\end{proof}

\section{The quantum response}

Return to the microscopic Hamiltonian
$$\widehat H_\ell=\sum_i\left(-\frac12\partial_{x_i}^2+V(x_i/\ell)\right)
 +g\sum_{i<j}\delta(x_i-x_j)$$
and take a stationary incoming state for each $\ell$. We require existence of the stated smeared expectations and retarded distributions, with the thermodynamic limit taken before long times. A natural candidate takes its incoming branches from boosted zero temperature seas with the stationary reservoir densities and velocities. This prescribes no outgoing fluctuation covariance. Prescribing macroscopic reservoir data does not by itself construct the state.

Write $n_\ell(X)$ for the stationary density at $\ell X$ and
$$N_\ell(b)=\int b(x/\ell)\widehat n(x)\,dx$$
for the integrated density observable, centered when taking fluctuations. Let $\rho_\ell,I_\ell,\tau_\ell$ be the retarded density, current and momentum flux responses to an impulse $F(X)\delta(t)$ in scaled time. For example
$$\int b(X)\rho_\ell(X,t)\,dX
 =-i{\bf1}_{t>0}\langle[N_\ell(b,\ell t),N_\ell(F,0)]\rangle$$
by the response formula of Kubo \cite{Kubo}. The factor $\ell$ from the time change cancels $1/\ell$ from the spatial average. The impulse is complex by linearity.

The exact local conservation laws give, on the whole time axis,
$$\partial_t\rho_\ell+\partial_X I_\ell=0,\qquad
 \partial_t I_\ell+\partial_X\tau_\ell=-V'\rho_\ell-n_\ell F'\delta(t)$$
with the fields zero for $t<0$. These equations include the equal time term. Indeed a potential impulse gives each particle the velocity increment $-F'$ and leaves the density fixed. The momentum flux includes the interaction term and the density derivative term. In field notation with $\widehat C=\Psi^{\dagger\,2}\Psi^2/2$ and $\widehat E=\partial_x\Psi^\dagger\partial_x\Psi/2+g\widehat C$, the flux is
$$\widehat\Pi=2\widehat E-g\widehat C-\partial_x^2\widehat n/4$$
as follows by differentiating the symmetrized number current using the field equation, or by pairing the momentum balance with a smooth displacement. Products at contact are understood as quadratic forms.

The quantity to estimate is $D_\ell=\tau_\ell-2v I_\ell-(c^2-v^2)\rho_\ell$ in the exterior. We have no sign for this commutator. The pressure inequality for diagonal mixtures cannot simply be differentiated to give one.

\begin{samepage}
\begin{thm}\label{causal}
Suppose $n_\ell\to n$ in distributions on $X>0$ and, for the chosen drive,
$$\partial_X D_\ell\longrightarrow0\quad\text{in }\mathcal D'((0,\infty)\times\mathbb R)$$
with position first and time second. Then $(\rho_\ell,I_\ell)$ converge there in distributions to the retarded acoustic impulse response. Only tests at a positive distance from $X=0$ and on bounded time intervals are required.
\end{thm}
\end{samepage}

\begin{proof}
Let $y=(\rho,I)^t$ and define
$$Ly=\partial_t y+\partial_X(B y)+C y,\qquad
 B=\begin{pmatrix}0&1\\ c^2-v^2&2v\end{pmatrix},\qquad C=\begin{pmatrix}0&0\\ V'&0\end{pmatrix}$$
so the acoustic impulse $y_E$ solves $Ly_E=(0,-nF'\delta(t))^t$. It is a smooth Cauchy problem for $t>0$ with initial data $(0,-nF')^t$.

Take a smooth compact test column $b$ in the exterior. Solve
$$-\partial_t p-B^t\partial_X p+C^tp=b$$
backwards with zero data later than the support of $b$. On any finite time interval the support stays in a compact subset of $X>0$. Indeed the characteristic velocities are $w,z$ and the eigenvectors are smooth since $2c$ stays positive. The leftmost backward propagation uses $w$, bounded by $C_1X$ near zero. The rightmost speed is bounded on the entire exterior. Thus a detector supported to the right of $X_0>0$ can only see points with $X\ge X_0 e^{-C_1T}$ over an elapsed time $T$, enlarging $C_1$ if necessary. Integration along characteristics, including the zero order coupling by iteration, gives the smooth adjoint solution with these support bounds.

Cut $p$ off at negative time, where the responses vanish. Testing the exact equations and subtracting gives
$$\langle y_\ell-y_E,b\rangle
 =-\langle n_\ell-n,F'p_2(\cdot,0)\rangle+\langle D_\ell,\partial_Xp_2\rangle$$
with bilinear distribution pairings. Both terms tend to zero. This argument uses finite propagation only for the test equation. The quantum gas may propagate signals arbitrarily fast.
\end{proof}

This identity explains why one can work away from the sonic point at fixed times. A window of length $T$ probes distances as small as order $e^{-GT}$ near the crossing. An estimate on every fixed exterior compact set need not hold on those changing sets when $T$ grows.

Alternatively one can work at real frequency. Define $H^{-1/2}(0,R)$ by duality against compact smooth tests with the $H^{1/2}(\mathbb R)$ norm after extension by zero.

\begin{samepage}
\begin{thm}\label{alternate}
Fix a real frequency $\omega>0$. Suppose the retarded boundary values exist, $n_\ell\to n$ and $\partial_X D_\ell\to0$ in distributions on the open exterior at this frequency. Assume the density responses are uniformly bounded in $H^{-1/2}(0,R)$ for some $R>0$, and $U_{-,\ell}\to0$ in distributions on the detector window. Then
$$\mathcal A[\rho_\ell]\longrightarrow\mathcal A_E[F]$$
for the given drive. No estimate on the stress at the crossing is required.
\end{thm}
\end{samepage}

\begin{proof}
By $I_\ell'=i\omega\rho_\ell$ the current minus its average against a fixed real interior bump of integral one is bounded in $L^2(0,R)$. Indeed subtracting the bump times the test integral gives a test with compact primitive of $H^1$ norm controlled by the original $L^2$ norm. In the momentum equation the missing constant has coefficient $2v'-i\omega$. Pairing with the bump gives imaginary part $-\omega$ for this coefficient and bounded remaining terms, hence an $L^2$ bound on $I_\ell$.

In Lemma \ref{window} average the inner cutoffs $\zeta(X/a_j)$ over $1\le j\le m$, $a_j=2^{-j}a_0$ below $R$ and the detector. At fixed $m$ the sources converge and the incoming term vanishes. Since $U_+$ contains $w$ and $R_+(0)=0$, we have $W=X(B_1\rho+B_2 I)$ near zero with smooth coefficients. The differentiated cutoffs therefore pair the fields with averages of
$$X^{-i\nu}(X/a_j)\zeta'(X/a_j)B(X)$$
with smooth $B$. Each has bounded $H^{1/2}$ norm by dilation. Their supports are disjoint, so at most two differences contribute at each pair in the difference integral. Thus the average costs $O(m^{-1/2})$ uniformly in $\ell$. Let $m\to\infty$ by dominated convergence for the smooth acoustic source.
\end{proof}

The singular homogeneous density $C X^{-1+i\nu}(1+o(1))$, $C\ne0$, is excluded. Its pairing with $\phi(X/a)$ on $(a,2a)$ can stay bounded away from zero in modulus, whereas these tests tend weakly to zero in $H^{1/2}$ by boundedness and their vanishing $L^2$ norm.

\section{Spectral tests}

There is a positive spectral test for the bulk hypothesis of Theorem \ref{causal}. It involves the stationary fluctuations of a single observable, with no division by the velocity $v+c$. Only $\partial_X D_\ell$ occurs, so a spatial constant in the stress is immaterial. For a real smooth test $b$ of integral zero supported on a compact subset of $X>0$ set
$$B_\ell(b)=\int b(x/\ell)
 \left(\widehat\Pi-2v(x/\ell)\widehat j-A(x/\ell)\widehat n\right)(x)\,dx$$
and center it. Write $\mu_{\ell,b}$ for its positive fluctuation measure in laboratory frequency $E$. Thus for a vector state of energy $E_0$ it places mass $|\langle a|B_\ell(b)|0\rangle|^2$ at $E_a-E_0$. For a stationary state use the spectral resolution of time translations in its stationary representation. Both signs of $E$ are retained.

\begin{samepage}
\begin{prop}\label{measure}
Suppose the centered variances of the real and imaginary parts of $N_\ell(F)$ stay bounded. It suffices for the bulk hypothesis that
$$Q_\ell(b)=\int_{\mathbb R}\frac{d\mu_{\ell,b}(E)}{(1+\ell |E|)^2}\longrightarrow0$$
for every such $b$. When the stress is a form we require spectral truncations converging to the smeared Kubo pairing, with the estimate for the full weighted measure.
\end{prop}
\end{samepage}

\begin{proof}
For a smooth compact time test $f$, integration by parts gives
$$\left|\int_0^\infty f(t)e^{\pm i\ell Et}\,dt\right|
 \le\frac{2\|f\|_{L^1}+2|f(0)|+2\|f'\|_{L^1}}{1+\ell|E|}$$
including the contribution from switch-on. Apply spectral Cauchy-Schwarz to each ordering in the commutator. The displayed integral in the statement to the power $1/2$ times the drive fluctuation norm bounds the pairing up to the test constant. This proves convergence on product tests.

For completeness, on a fixed compact space interval the pairings with $b=\partial_X h$, divided by the time test norm above, form a pointwise bounded family of distributions in $b$. Uniform boundedness gives one finite spatial order in $h$ and a common constant. A smooth test on a rectangle can be expanded after extension by zero in a double Fourier series, multiplying each factor by a fixed cutoff equal to one on the support. Rapid decay of the coefficients beats the polynomial bound on the pairings. Termwise convergence gives the result.
\end{proof}

This sufficient condition can discard cancellations between the $2$ orderings. For example, it follows by splitting at $\varepsilon$ if $d\mu_{\ell,b}/(1+\ell|E|)$ has bounded mass and
$$\lim_{\varepsilon\downarrow0}\limsup_{\ell\to\infty}
 \int_{|E|<\varepsilon}\frac{d\mu_{\ell,b}(E)}{1+\ell|E|}=0.$$
On the ring a single stress measure involves the fourth power of the energy. The following identity supplies the extra control.

\begin{samepage}
\begin{lem}\label{third}
For the uniform ground state let $T_0,W_0$ be the total kinetic and interaction energies. With $p_r=2\pi r$, $r>0$, $y_a=L(E_a-E_0)$ and $b_a=|\langle a|N_r|0\rangle|^2$, we have
$$\sum_a y_a^3 b_a=p_r^4\left(\frac{3T_0+W_0}{L}+\frac{n p_r^2}{8L^2}\right)$$
at every finite $L$.
\end{lem}
\end{samepage}

\begin{proof}
Put $p=p_r/L$. For a real smooth periodic function $f$ move every coordinate by $\phi_s(x)=x+s f(x)$ and transport the normalized ground wave function $\Psi$ by this change of variable. Thus
$$\Psi_s(\phi_s(x_1),\ldots,\phi_s(x_N))
 =\Psi(x_1,\ldots,x_N)\prod_i(1+s f'(x_i))^{-1/2}$$
for small $s$. The tangent is $-iJ(f)\Psi$ with
$$J(f)=\frac12\sum_i(f(x_i)P_i+P_i f(x_i)),\qquad P_i=-i\partial_{x_i}$$
the number current tested against $f$. This differentiation holds in the energy form norm. Indeed the change preserves each ordering region, where the Bethe wave function is a finite sum of plane waves. Its value and the transported traces match on each collision face. Taylor expansion on the closed regions thus gives convergence in the first Sobolev norm, which controls contact traces at fixed $N,L$.

Write $\overline h$ for the spatial mean of $h$. By translation invariance the energy of the transported state is
$$T_0\overline{(1+sf')^{-2}}+
 W_0\overline{(1+sf')^{-1}}+
 \frac{Ns^2}{8}\overline{(f'')^2(1+sf')^{-4}}$$
by changing variables in the energy form. Each contact delta supplies one inverse Jacobian. In the kinetic term the mixed derivative is zero after integrating the other variables, since it is proportional to the derivative of the constant one-particle density. Subtract the ground energy. The coefficient of $s^2$ gives
$$\langle J(f)\Psi,(\widehat H-E_0)J(f)\Psi\rangle
 =(3T_0+W_0)\overline{(f')^2}+\frac N8\overline{(f'')^2}$$
in form notation, since $\widehat H-E_0$ annihilates $\Psi$. Take $f=\cos(px)$ and $f=\sin(px)$ and add. The result is the same as for $e^{ipx}$ by momentum orthogonality and parity. Finally $[\widehat H,N_r]=pJ(e^{ipx})$. Multiply by $L^3p^2$ to obtain the identity.
\end{proof}

How much of this third moment comes from the $r$ moves which exhaust the first? Write $e=e(n,g)$ and take coupling derivatives at fixed density.

\begin{samepage}
\begin{prop}\label{thirdloss}
With a prime omitting the $r$ states of Theorem \ref{ff}, we have
$$\lim_{L\to\infty}\frac1{p_r^4}\sum_a' y_a^3 b_a
 =3t+w-\frac{nc^2}2=-\frac{g^2}2 e_{gg}>0,\qquad
 w=ge_g,\qquad t=e-w$$
for every $n,g>0$.
\end{prop}
\end{samepage}

\begin{proof}
The energy per length is concave in $g$ by the variational principle. Its derivative converges by bounding it between difference quotients, since $e$ is smooth. Thus $W_0/L\to w$ by differentiation of the simple ground energy. The selected contribution divided by $p_r^4$ tends to $nc^2/2$ by Theorem \ref{ff}. Use Lemma \ref{third}, $e=n^3\varepsilon(g/n)$ and $c^2=ne_{nn}$ for the equalities.

We prove strictness. On the occupied interval put $u=Y/Z$, $d\rho=Z\,dx/(2\pi)$ and
$$\mathcal M f(x)=f(x)+\int K(x-y)(f(x)-f(y))\,d\rho(y).$$
Thus $\mathcal M u=x$ and $\mathcal M^{-1}$ preserves increasing functions by Lemma \ref{gaporder} and the midpoint approximation of Proposition \ref{gaplimit}, first on smooth functions. We claim that $1/2\le u'<1$.

For the lower bound extend $Z$ by zero and write $P_g=K/(2\pi)$ on the line. Then $F=Z-P_g*Z\le1$, with equality on the interval. We have
$$(\mathcal M x)'=1-g(\partial_g P_g)*Z=1+B_g*F\le2.$$
Indeed $K(s)+sK'(s)=-g\partial_g K(s)$ and the multiplier of $B_g$ is
$$\frac{g|\xi|}{e^{g|\xi|}-1}
 =e^{-g|\xi|/2}\frac{g\xi/2}{\sinh(g\xi/2)}.$$
These factors are the Fourier transforms of the probability densities $P_{g/2}$ and $\pi\,{\rm sech}^2(\pi x/g)/(2g)$, the latter by the beta integral. Hence $u-x/2=\mathcal M^{-1}(x-\mathcal M x/2)$ is increasing. For the upper bound let $R(x,y)$ be the dressing of $K(x-y)$ in $x$ and put $Z_*=Z(Q)$. Differentiation and integration by parts give $2\pi Z'(x)=Z_*(R(x,-Q)-R(x,Q))$ and, using the equation for $Y$,
$$Z(x)(1-u'(x))=\frac{Z_*}{2\pi}
 \big((c-u(x))R(x,Q)+(c+u(x))R(x,-Q)\big)>0$$
by $u(\pm Q)=\pm c$, monotonicity and positivity of the resolvent series.

Now return to the fixed labels $s,t$ of Proposition \ref{gaplimit}, writing $u_s=u(h(s))$, $d=h(s)-h(t)$, $b=u_s-u_t$. Set $D=g\partial_g$. By scaling, $v=Dh=h-u$, since $n\partial_nh=u$ in these coordinates. Thus $DK(d)=-K(d)-K'(d)b$ and
$$\mathcal M Du=2v+n\int K'(d)b^2\,dt.$$
By symmetry of $\mathcal M$, $v=(\mathcal M-1)u$ and $e=n\int h^2/2$, we get
$$\begin{aligned}
 -g^2e_{gg}&=n\int(hDu-v^2)\,ds\\
 &=\frac{n^2}2\iint K(d)b\left(3b-d-\frac{2db^2}{g^2+d^2}\right)ds\,dt.
\end{aligned}$$
For $d\ne0$ put $\eta=b/d\in[1/2,1]$. The factor after $K(d)$ is
$$d^2\eta\left((1-\eta)(2\eta-1)+\frac{2g^2\eta^2}{g^2+d^2}\right)>0$$
as required.
\end{proof}

Relative to the selected part the excess is about $11.58\%$ at $g/n=1$. At the broad guide and tight tube couplings it is respectively $0.37\%$ and $13.28\%$ by \texttt{coefficients.py}. The program compares the positive integral with energy derivatives.

\begin{samepage}
\begin{thm}\label{positivering}
For the ground gas on a uniform ring at fixed $n,g>0$, including any sequence of bounded allowed boosts, the positive test of Proposition \ref{measure} holds with $\ell=L$ for every smooth periodic stress test of mean zero in $x/L$. The centered integrated density variances for smooth periodic tests are bounded as well, including at a limiting sonic boost.
\end{thm}
\end{samepage}

\begin{proof}
For each fixed $r>0$ the rest frame expression for the stress integral is
$$\sum_a\frac{((y_a/p_r)^2-c^2)^2}{(1+y_a)^2}\,b_a$$
by the $2$ conservation laws on matrix elements. The $r$ states of Theorem \ref{ff} contribute $o(1)$. For all other states the sum of $y_a b_a$ tends to zero, while the sum of $y_a^3 b_a$ is bounded by Lemma \ref{third}. Thus their sum of $y_a^2 b_a$ tends to zero by Cauchy-Schwarz.

There is a uniform lower bound on $y_a$ for every excited state, independent of the momentum sector. Indeed the gap argument of Theorem \ref{ringfreq} bounds it below by a positive constant if any displacement jumps. The mean term still has the sign of a square. If all displacements are the same nonzero integer $d$, the roots are boosted and $y_a=2\pi^2 n d^2$. Thus the remaining sum of $b_a$ also tends to zero. This proves the assertion for one mode. A boost by $v_L$ leaves the rest frame defect matrix elements unchanged and replaces the denominator by $(1+|y_a+v_Lp_r|)^2$. This costs at most a factor $(1+|v_Lp_r|)^2$ in the bound. Negative $r$ follow by parity in the rest frame.

For the total contribution at index $r\ne0$, the gap and the first moment bound $\sum b_a$ by $C p_r^2$. The third moment and Cauchy-Schwarz bound $\sum y_a^2 b_a$ by $C(|p_r|^3+|p_r|^4)$ for $L\ge1$. Thus all estimates grow at most polynomially in $r$. Momentum orthogonality and rapid decay of the Fourier coefficients give the result. The integrated density in mode zero is constant in this sector. The integrated stress may fluctuate, but only its spatial derivative enters the response equations.
\end{proof}

\section{The missing weight}

The $1/L$ corrections to the individual weights cancel in pairs. Midpoint rapidities exhibit the cancellation. The first surviving logarithm comes from the ends of the occupied interval.

Keep $n,g$ in compact subsets of $(0,\infty)$. Put $Z_*=Z(Q)$ and $u=Y/Z$, with derivatives in the rapidity at fixed occupied interval. Let $R(x,y)$ be the dressing in $x$ of $K(x-y)$ on $[-Q,Q]$, and put $H_s=\sum_{i=1}^s1/i$, $H_0=0$. We use $O_{\rm p}(b)$ for a bound $C(1+r)^d b$ with fixed $C,d$. Set $\Lambda=\log(2L)$.

\begin{samepage}
\begin{thm}\label{quantitative}
In Theorem \ref{ff} write $s=N-h$, $F_s=|\langle a|N_r|0\rangle|$ and $y_s=L(E_a-E_0)$. For $1\le r\le L^{1/100}$ and $0\le s<r$ we have
$$\begin{aligned}
 F_s&=Z_*+\frac{\pi(r-1-2s)Z'(Q)}{LZ_*}
 +\frac{rR(Q,Q)}L(H_{r-1-s}-H_s)\\
 &\quad-\frac{r^2R(Q,-Q)^2}{Z_*}\frac{\log L}{L^2}+O_{\rm p}(L^{-2}),\\
 y_s&=2\pi rc+\frac{2\pi^2 r(r-1-2s)u'(Q)}{L Z_*}+O_{\rm p}(L^{-2})
\end{aligned}$$
uniformly in $s$. In particular the missing energy weighted sum satisfies
$$0\le\frac n2(2\pi r)^2-\sum_{s=0}^{r-1}y_s F_s^2
 =4\pi c r^4R(Q,-Q)^2\frac{\log L}{L^2}+O_{\rm p}(L^{-2})$$
throughout this range.
\end{thm}
\end{samepage}

\begin{proof}
Use the labeling of Theorem \ref{ff}, keeping the moved index $h$ even after it passes the others. Set $m_i=(\lambda_i+\mu_i)/2$, $\delta_i=\mu_i-\lambda_i$ and, for this proof, evaluate the matrices at the midpoint,
$$K_{ij}=K(m_i-m_j),\qquad A_i=L+\sum_j K_{ij},\qquad
 A={\rm diag}(A_i),\qquad G=A-K.$$
Here $K$ on the right denotes the matrix. Write $R_{ij}$ for the entries of $K+KG^{-1}K$. They are bounded and Lipschitz in the $2$ row and column rapidities for a fixed array, since $G^{-1}$ has positive entries with row sums $1/L$. In particular $G^{-1}=A^{-1}+A^{-1}(R_{ij})A^{-1}.$ As before $\sum\delta_i=2\pi r/L$ with positive terms and $\delta_j\le Cr/L^2$ for $j\ne h$. By central differencing the Bethe equations,
$$\|G\delta-2\pi r e_h\|_1\le C\sum_{ij}|\delta_i-\delta_j|^3\le Cr^3/L^2.$$
Consequently
$$\delta_h=\frac{2\pi r}{A_h}\left(1+\frac{R_{hh}}{A_h}\right)+O_{\rm p}(L^{-3}),\qquad
 \delta_j=\frac{2\pi r R_{jh}}{A_j A_h}+O_{\rm p}(L^{-3})\quad(j\ne h).$$

By Proposition \ref{gaplimit}, replacing the integral against $Z(x)\,dx/(2\pi)$ by $L^{-1}\sum_j$ at the ground roots costs $O(L^{-2})$ on bounded smooth families. Changing to the midpoints costs $O(r/L^2)$. Thus $A_j/L=Z(m_j)+O_{\rm p}(L^{-2})$ and $L(G^{-1}m)_j=u(m_j)+O_{\rm p}(L^{-2})$, by substitution in the linear system. The same quadrature gives $R_{hh}=R(m_h,m_h)+O_{\rm p}(L^{-2})$ by substituting the dressed kernel in the system with matrix $1-K A^{-1}$, whose inverse $AG^{-1}$ is uniformly bounded in row norm. The dressing formulas extend smoothly past $Q$. Ground state midpoint spacing at the edge gives
$$\lambda_h=Q-\frac{2\pi(s+1/2)}{L Z_*}+O_{\rm p}(L^{-2}),\qquad
 m_h=Q+\frac{\pi(r-1-2s)}{L Z_*}+O_{\rm p}(L^{-2}).$$
Since $y_s=Lm^t\delta$, the central difference estimate proves the energy assertion.

We now take the geometric mean of the $2$ exact absolute form factor formulas in the proof of Theorem \ref{ff}, interchanging $\lambda,\mu$. We detail the error terms since a relative bound of order $1/L$ at this step would lose the cancellation. Put $\lambda(t)=m-t\delta/2,~\mu(t)=m+t\delta/2,~-1\le t\le1.$ Use $V_j(t)$ from that proof at these arguments. The smooth double product cancels exactly between the $2$ orders. The product over $j\ne h$ of the geometric means of $|V_j(1)|,|V_j(-1)|$ is $1+O_{\rm p}(L^{-2})$. Indeed each logarithmic term is half a mixed second difference of $\log|x+ig|$, bounded by $C\delta_j\delta_k$ for indices $j,k$. The geometric mean of the $2$ Gaudin determinants equals $\det G$ up to the same relative error. To see this differentiate $\log\det G_{\lambda(t)}$ twice. The first and second derivatives of the matrix have trace norms at most $Cr$ and $Cr^2/L$, respectively, by summing the rank one pair matrices times $C|\delta_j-\delta_k|$ and $C|\delta_j-\delta_k|^2$. The inverse has norm at most $1/L$, which bounds the second derivative of the logarithm by $Cr^2/L^2$.

For $j\ne h$ put
$$D_j(t)=L+\sum_k\int_{-1/2}^{1/2}
 K(m_j-m_k+t(a\delta_j-\delta_k/2))\,da.$$
At $t=\pm1$ the phase identity of Theorem \ref{ff} gives
$$|V_j(t)-\overline{V_j(t)}|
 =|V_j(t)|\delta_j D_j(t)\,{\rm sinc}(\delta_j D_j(t)/2),\qquad
 {\rm sinc}(x)=\sin(x)/x.$$
We have $D_j(0)=A_j$, $|D_j'|\le Cr/L$, $|D_j''|\le Cr^2/L^2$. The geometric mean of the products of the $D_j$ thus equals $\prod_{j\ne h} A_j$ up to relative error $O_{\rm p}(L^{-2})$. The logarithm of the geometric mean of the sinc products is
$$-\frac1{24}\sum_{j\ne h}\delta_j^2 A_j^2+O_{\rm p}(L^{-2})$$
by Taylor expansion at zero.

For the determinant $1+U$ keep row $h$ zero. In the other rows interpolate the prefactor of the product and kernel difference by
$$-\frac{1}{|V_j(t)|D_j(t)\,{\rm sinc}(t\delta_j D_j(t)/2)}.$$
This agrees at both ends by the signed phase formula. In the product combine the factor with $k=h$ and the kernel difference. The result is $\mu_h(t)-\lambda_j(t)$ times a smooth divided difference, up to sign. This removes any apparent singularity when root labels cross. The remaining factors are $1+t\delta_k/(\lambda_k(t)-\lambda_j(t))$ for $k\ne j,h$. Their deviations from $1$ and their first $2$ derivatives are bounded respectively by
$$\frac{Cr}{L|k-j|},\qquad \frac{Cr}{L|k-j|},\qquad
 \frac{Cr^2}{L^2|k-j|^2}$$
by spacing off $h$. For a sharp bound we keep the signs in the logarithmic derivative of this product. Uniformly in $t$, it is
$$\frac{\delta_j A_j}{2\pi}
 \left(H_{N-j}-H_{j-1}-\frac1{h-j}\right)+O_{\rm p}(L^{-1}).$$
Indeed each summand differs from $\delta_k/(\lambda_k-\lambda_j)$, using ground distances, by $O_{\rm p}(L^{-2}|k-j|^{-2})$. Replacing $\delta_k$ by $\delta_j$ and the distance by $2\pi(k-j)/A_j$ costs $O_{\rm p}(L^{-2})$ per summand, by the resolvent estimate and the counting function. The second logarithmic derivative is $O_{\rm p}(L^{-2})$ by summing inverse squares.

Put $B_j=1+|H_{N-j}-H_{j-1}|$. Its mean square is bounded by comparison with the integral of $1+\log^2 x$ on $(0,1)$. The product stays bounded. The derivatives of $\log|V_j(t)|$ are bounded by $Cr/L,Cr^2/L^2$. Thus the determinant entries before adding the identity are bounded by $C/L$, their derivatives of orders $a=1,2$ by $O_{\rm p}(B_j^a/L^{1+a})$. In the principal minor expansion Hadamard's inequality bounds order $d$ by $C^d d^{d/2}/d!$. Differentiation adds factors bounded after summing over indices by $O_{\rm p}(d/L)$ and $O_{\rm p}(d^2/L^2)$ by multilinearity and the mean square bound. At zero the determinant is $\det(A^{-1}G) A_h/L$ by Theorem \ref{ff}, bounded away from zero. The first derivative bound $Cr\Lambda/L$ obtained even without signs keeps it so. Taking the geometric mean at the endpoints therefore changes this value by a relative $O_{\rm p}(L^{-2})$.

It remains to compute the Cauchy product after extracting $\prod_j\delta_j^{-1}$. Write $x_j=h_n(I_j/N)$ for the continuum ground abscissae of Proposition \ref{gaplimit}, $R_j=R(x_j,Q)$, $a=R(Q,Q)$, $b=R(-Q,Q)$. For $d=j-k\ne0$,
$$\frac{(2\pi d/L)^2}{(x_j-x_k)^2 Z(x_j) Z(x_k)}
 =1+O(d^2/L^2)$$
because $2\pi d/L$ is the integral of $Z$ between the abscissae and its average differs from the geometric mean of the endpoint values by $O(d^2/L^2)$.

For $j,k\ne h$ the mixed distances equal $x_j-x_k$ up to $O_{\rm p}(L^{-2})$. The pair correction inside the absolute value in Theorem \ref{ff} is therefore
$$\frac{r^2}{L^2 Z_*^2 d^2}\frac{R_j^2+R_k^2}{2}
 +O_{\rm p}\left(\frac1{L^3 d^2}+\frac1{L^4}\right)$$
by the shift formulas and $(R_j-R_k)^2=O(d^2/L^2)$. The errors and squared corrections sum to $O_{\rm p}(L^{-2})$. Sum the leading term over ordered pairs with factor $1/2$. Extending the inner sum of inverse squares to all nonzero integers gives $\sum_{j\ne h}\delta_j^2 A_j^2/24$ up to $O_{\rm p}(L^{-2})$, canceling the sinc term. The omitted $k=h$ costs $O_{\rm p}(L^{-2})$. The $2$ outside tails are $1/j+1/(N+1-j)$ up to summable errors. In each tail we can use the corresponding endpoint value of $R_j$ at a total cost $O_{\rm p}(L^{-2})$ by Lipschitz continuity. Thus the logarithm left after cancellation is
$$-\frac{r^2(a^2+b^2)}{2 L^2 Z_*^2}\log L+O_{\rm p}(L^{-2}).$$

For a pair involving $h$ put $d=h-j$. The mixed distances are $x_h-x_j$ and $(x_h-x_j)(d+r)/d$ up to relative errors $O_{\rm p}(1/L)$. Indeed the first assertion uses $\delta_j=O(r/L^2)$. For the second, $\delta_h=2\pi r/(LZ_*)+O_{\rm p}(L^{-2})$ and $(x_h-x_j)/d=2\pi/(L Z_*)+O_{\rm p}((1+|d|)/L^2)$, with $d+r\ge1$. Thus by the same spacing identity the correction is
$$\frac{r^2R_j}{L Z_* d(d+r)}
 \left(1+O_{\rm p}(L^{-1})+O(d^2/L^2)\right).$$
The errors and squares again sum to $O_{\rm p}(L^{-2})$. Now
$$R_j=a-\frac{2\pi d}{L Z_*}\partial_x R(Q,Q)+O_{\rm p}(L^{-1}+d^2/L^2).$$
The constant term gives $a(1+r(H_{r-1-s}-H_s))/(L Z_*)$ up to $O_{\rm p}(L^{-2})$ by partial fractions, summing over $d\ge-s$, $d\ne0$ and extending the upper end to infinity. The linear term gives $-2\pi\partial_xR(Q,Q)r^2\log L/(L Z_*)^2$ to the same precision. Differentiating the resolvent equation and integrating by parts gives
$$(\partial_x+\partial_y)R(x,y)
 =\frac{R(x,-Q)R(-Q,y)-R(x,Q)R(Q,y)}{2\pi}.$$
Hence $-2\pi\partial_x R(Q,Q)=(a^2-b^2)/2$ by symmetry. Combining the logarithms leaves just $-r^2 b^2\log L/(L Z_*)^2$.

After the cancellations the prefactor for the integrated density is $(2\pi r/L)/\delta_h$. Its relative correction $-R_{hh}/A_h$ cancels the term $a/(L Z_*)$ up to $O_{\rm p}(L^{-2})$. Expanding $A_h/L$ at $Q$ proves the formula for $F_s$. The terms of order $1/L$ in $F_s,y_s$ change sign under $s\mapsto r-1-s$. The common logarithm survives summation, giving the stated coefficient.
\end{proof}

We apply this estimate to the positive spectral tests. For a smooth mean zero periodic function $b$ in $x/L$ write
$$q_j(b)=\int\frac{d\mu_{L,b}(E)}{(1+L|E|)^{2j}}$$
for the centered stress defect of Theorem \ref{positivering}.

\begin{samepage}
\begin{cor}\label{quantitativefilter}
For the rings of Theorem \ref{positivering} we have
$$q_1(b)=O(\sqrt{\Lambda}/L),\qquad q_2(b)=O(\Lambda/L^2)$$
uniformly for bounded boosts, compact positive ranges of $n,g$ and bounded smooth families of mean zero tests.
\end{cor}
\end{samepage}

\begin{proof}
In mode $1\le r\le L^{1/100}$ the selected states contribute $O_{\rm p}(L^{-2})$ to both tests since $(y_s/(2\pi r))^2-c^2=O_{\rm p}(L^{-1})$. On the remainder the uniform scaled gap from Theorem \ref{ringfreq} bounds the sum of the squared matrix elements by $O_{\rm p}(\Lambda/L^2)$. This suffices for $q_2$ because the fourth power in the denominator absorbs the fourth power of the energy, at polynomial cost in the index for a bounded boost. For $q_1$ we also need the remaining second moment. By Cauchy-Schwarz it is bounded by the geometric mean of the missing first moment and the third moment of Lemma \ref{third}, hence by $O_{\rm p}(\sqrt{\Lambda}/L)$. For larger indices use the polynomial bounds of Theorem \ref{positivering} and rapid Fourier decay, giving a tail smaller than either rate. Negative indices follow by parity in the rest frame.
\end{proof}

At $g=n=1$, $r=2$, the coefficients of $1/L$ in $F_0,F_1$ are approximately $\pm4.761909$, those in $y_0,y_1$ are $\pm16.500284$. At $256$ particles the maximum errors after these corrections are $0.000434,0.001995$ by \texttt{exterior.py}. For the missing fraction $m_L$ the predicted logarithmic coefficient in $L^2m_L$ is $1.404993$. Subtracting $1.404993\log L$ gives $-2.7398,-2.7380,-2.7374,-2.7371$ at $128,256,512,1024$ atoms by \texttt{sharp.py}.

For rubidium at $n=1$, $r=2$, the coefficient of $1/N$ in $S_N$ simplifies to $(3R(Q,Q)+\pi/c)/(2Z_*)$ by the endpoint derivatives of $Z,u$ in the proof of Proposition \ref{thirdloss}. It is $786.695$ in the broad guide and $2.30902$ in the tight tube by \texttt{coefficients.py}. The large coefficient explains why the first correction cannot be used at small $N$ in the broad guide.

\section{The constant stress}

Cutting a test of integral zero into pieces usually destroys this cancellation. On a ring the extra term involves the total contact
$$C=\partial_g\widehat H=\sum_{i<j}\delta(x_i-x_j)$$
because the integrated momentum flux is $2\widehat H-gC$. Its matrix elements are accessible through a determinant of Piroli and Calabrese \cite{PC}. There is a difficulty when the $2$ states share a root, as happens at zero for odd particle number and symmetric Bethe numbers.

We remove this difficulty by adding a particle with very large momentum. Fix $N,L$ and an excited state $a$ of total momentum zero. For both $a$ and the ground state subtract $1/2$ from each Bethe number, then append the same allowed Bethe number $M$ above both sets. This gives a pair of states $a_M,0_M$ with $N+1$ particles and equal total momentum.

\begin{samepage}
\begin{lem}\label{disjoint}
For each sufficiently large $M$ the enlarged sets of roots are disjoint outside a discrete set of $g>0$. Moreover
$$|\langle a_M|C|0_M\rangle|\longrightarrow|\langle a|C|0\rangle|$$
as $M\to\infty$ at fixed $g$, with $C$ taken in the respective particle sectors.
\end{lem}
\end{samepage}

\begin{proof}
For either enlarged set write $b$ for the Bethe numbers times $2\pi/L$, including $B=2\pi M/L$, and $\bar b$ for their mean. The $2$ sets have the same sum. Write $\Delta_k$ for the excited minus reference difference of $\sum_i b_i^k$. This is independent of $B$ and $\Delta_2>0$ since the original centered consecutive numbers uniquely minimize the sum of squares.

At fixed $M$ let $g\to\infty$. Put $A=1+2(N+1)/(gL)$, $u=1/(gA)$ and $q_i=\bar b+A(p_i-\bar b)$ for the enlarged roots $p_i$. Summing the equations gives $\bar p=\bar b$. With $S_{k,i}(q)=\sum_j(q_i-q_j)^k$, expansion of the arctangent gives
$$q=b+\frac{2u^3}{3L}S_3(q)-\frac{2u^5}{5L}S_5(q)+O(u^7)$$
since the linear phase is absorbed in $A$. The roots are real analytic for $g>0$ and the equation in $u$ is analytic at zero. A persistent common root requires a common entry $b_i=x$ in the $2$ lists. The difference in the cubic coefficient is proportional to $3x\Delta_2-\Delta_3$, excluding $x=B$ for large $B$.

For a fixed common $x$ use the coefficient of $u^6$. Apart from the factor $3(2/(3L))^2$ it is
$$\sum_j (x-b_j)^2(S_{3,i}(b)-S_{3,j}(b))$$
by substitution. The terms with finite $b_j$ are $O(B^2)$ since the cubic terms in $B$ cancel inside the parentheses. The difference of the terms with $b_j=B$ is $3(x-B)^3\Delta_2$. Hence coincidences cannot persist for any sufficiently large $M$.

Now fix $g$ and let $M$ grow. The high root is $P=B-N\pi/L+o(1)$ and the other roots tend to the original ones. Indeed the extra phase tends to $-\pi$ in each finite equation, canceling the shift of the numbers. Uniqueness gives convergence. By the coordinate wave function, up to a common phase the enlarged normalized vector of either original wave function $\Phi$ is
$$\frac1{\sqrt{(N+1)L}}\sum_j e^{iP x_j}\Phi(x_1,\ldots,\widehat{x_j},\ldots,x_{N+1})+o(1)$$
uniformly on closed ordering regions, with a hat indicating omission. The scattering factors involving the high root tend to one and distinct terms are asymptotically orthogonal by oscillation. The same approximation holds on collision faces. In the contact integral equal spectator indices give the original matrix element from collisions avoiding that index. Collisions involving that index give a multiple of the overlap, zero by orthogonality. Unequal indices give oscillatory integrals tending to zero except when those $2$ coordinates collide, again giving a multiple of the overlap.
\end{proof}

We use total energies and normalized states. The constants in the bounds below are uniform for $n,g$ in compact positive intervals. The determinant has a row for each rapidity. The rows at unchanged Bethe numbers have a diagonal term of order one. Each missing number, or hole, costs a factor of order $1/L$. At zero momentum there must be at least $2$ such losses in a bounded window of scaled energy. This count uses the missing Bethe numbers, independently of how many rapidities change. In particular a rapidity which shifts by order $L^{-2}$ can correspond to an unchanged number.

\begin{samepage}
\begin{lem}\label{zerocontact}
Fix $R>0$. If an excited state $a$ has momentum zero and $0<L(E_a-E_0)\le R$, then
$$|\langle a|C|0\rangle|\le C_R/L$$
for all sufficiently large $N$.
\end{lem}
\end{samepage}

\begin{proof}
By the gap argument of Theorem \ref{ringfreq} at total displacement zero, only boundedly many end places can change and the sum of the absolute displacements is bounded. The number of states in the window is bounded and $\Delta=E_a-E_0$ is comparable to $1/L$. There must be particles beyond both ends of the ground interval. Thus the number $d$ of holes is at least $2$.

Write $\lambda_j$ for the ground roots. Pair the excited roots $\mu_j$ by common Bethe numbers wherever possible, pairing each of the $d$ remaining particles with a hole at the same end. Put $\delta_j=\mu_j-\lambda_j$. The averaged Gaudin matrix argument of Theorem \ref{ff}, using its inverse column sums, gives $\sum|\delta_j|=O_R(1/L)$. At matched places $\delta_j=O_R(L^{-2})$ by the individual equations. At holes $|\delta_j|$ is comparable to $1/L$ by the nonzero integer change in the same equations.

Set $A_j=L+\sum_k K(\lambda_j-\lambda_k)$ and
$$V(t)=\prod_k\frac{\mu_k-t+ig}{\lambda_k-t+ig},\qquad D(t)=V(t)-\overline{V(t)}$$
for real $t$. Choose $2$ fixed real numbers $u,w$ at distance at least one to the right of all original roots. We claim that $|D(u)|,|D(w)|$ are comparable to $\Delta$. In increasing order the excited roots have larger or equal gaps by Lemma \ref{gaporder}, and the same sum. Hence $\sum\phi(\mu_j)\ge\sum\phi(\lambda_j)$ for convex $\phi$, by the supporting lines at $\lambda_j$ and the common ordering of $\phi'(\lambda_j)$ and the sorted shifts. For $t=u,w$ the function $f(x)=\arg(x-t+ig)$ has $-f''$ bounded above and below by positive constants on the root interval. Comparing $-f$ with multiples of $x^2/2$ proves that the absolute phase difference is comparable to $\Delta$. Also $|V(t)|=1+O_R(1/L)$ uniformly on the real axis.

For disjoint roots use equations (13), (22)-(26) of Piroli and Calabrese \cite{PC}. In their energy convention the difference is $2\Delta$. At equal momentum their polynomial prefactor is proportional to $\Delta^2$. Absorb $D(\lambda_j)/(A_j\delta_j)$ into row $j$ of their determinant, canceling before evaluating. The resulting matrix is
$$\begin{aligned}
 T_{jk}&=\frac{D(\lambda_j)}{A_j\delta_j}{\bf1}_{j=k}+\frac{i}{A_j}P_j
 \left(K(\lambda_j-\lambda_k)-K(u-\lambda_k)K(w-\lambda_j)\right),\\
 P_j&=\prod_{s\ne j}\left(1+\frac{\delta_s}{\lambda_s-\lambda_j}\right)
\end{aligned}$$
and the modulus of the normalized local contact matrix element, including the factor $1/g$ for the local operator, is
$$\begin{aligned}
 &\frac{\Delta^2|\det T|}{g|D(u)D(w)|}\frac{\prod A_j}{\sqrt{\det G_\lambda\det G_\mu}}
 \prod_{j,k}\left|\frac{\lambda_j-\lambda_k+ig}{\mu_j-\mu_k+ig}\right|^{1/2}\\
 &\hspace{20mm}\times\prod_{j<k}\left|1+\frac{\delta_j\delta_k}{(\mu_j-\lambda_k)(\lambda_j-\mu_k)}\right|
\end{aligned}$$
after the diagonal cancellation in the Cauchy quotient.

This expression applies also at shared roots with the following prescription. At a matched index the $2$ Bethe equations give
$$-2\arg V(\lambda_j)=\int_{\lambda_j}^{\mu_j}\left(L+\sum_s K(t-\mu_s)\right)dt$$
with phase near zero. Use this identity to extend the quotient $D(\lambda_j)/\delta_j$ continuously at zero shift. Apply the determinant to the enlarged states of Lemma \ref{disjoint}, matching the high roots. For fixed $N,L$ and large $M$ the auxiliary denominators remain nonzero by convergence, and the other mixed distances off the diagonal stay positive in modulus by Bethe spacing and the pairing. Thus the value extends in $g$ by continuity along actual Bethe solutions. As $M\to\infty$ the high row and column have vanishing off-diagonal entries. The high diagonal entry tends to
$$-i+\frac{i K(0)}{L+K(0)}=\frac{-i L}{L+K(0)}$$
by the matched phase identity, since the self term is included in $A_j$. Its modulus cancels the extra factor $(L+K(0))/L$ in the Gaudin ratio. The high root factors in the $2$ remaining products tend to one. The high energy difference tends to zero since the $2$ high roots differ by $O_{N,L}(B^{-2})$ by subtraction of their equations and decay of $K$. This proves the prescription by Lemma \ref{disjoint}, before taking any large volume limit.

The Gaudin ratio is bounded as in Theorem \ref{ff}, since $K$ is positive definite and the summed absolute change of its entries is $O_R(1)$. The smooth double product is bounded by the same change estimate for $\log|x+ig|$. For $j\ne k$ the mixed distances are at least $c_R|j-k|/L$ by spacing, since a moved particle is beyond the edge and its hole is within boundedly many places of that edge. Thus the sum of the absolute corrections in the last product is at most $C_R L^2(\sum|\delta_j|)^2=O_R(1)$.

The second matrix term is entrywise $O_R(1/L)$ by spacing and $L\sum|\delta_j|=O_R(1)$. At a hole the first term is also $O_R(1/L)$ since $V(\lambda_j)=1+O_R(1/L)$. Elsewhere the phase identity gives diagonal modulus at most $1+C_R/L$ for the first term. In the determinant expansion selecting $m$ rows of the second term, say $k$ at holes, the remaining holes supply $O_R(L^{k-d})$. There are at most $2^d N^{m-k}/(m-k)!$ choices and each corresponding minor is bounded by $(C_R\sqrt m/L)^m$ by Hadamard's inequality. Summing gives $|\det T|=O_R(L^{-d})$ since $d$ is bounded. Integration over the ring costs a factor $L$.
\end{proof}

Only the bounded scaled energies require the contact determinant.

\begin{samepage}
\begin{thm}\label{zero}
Theorem \ref{positivering} holds for arbitrary smooth periodic stress tests, including the constant test, uniformly for $n,g$ in compact positive intervals and bounded allowed boosts.
\end{thm}
\end{samepage}

\begin{proof}
In the ground state the centered integrated stress defect acts as $-g$ times the centered total contact, since total energy, momentum and number have no fluctuations. Boosting leaves these rest frame matrix elements and the energy differences at equal momentum unchanged. Differentiating the ground state equation in form sense gives
$$\sum_{a\ne0}\frac{|\langle a|C|0\rangle|^2}{E_a-E_0}=-\frac12\partial_g^2 E_0=O(L)$$
by simplicity of the ground state and linearity of the form in $g$. Indeed the first derivative of the normalized vector orthogonal to the ground state has coefficients $-\langle a|C|0\rangle/(E_a-E_0)$ and finite form norm by the coordinate wave function. In fact $L^{-1}\partial_g^2 E_0=e_{gg}+O(L^{-2})$. Differentiate the midpoint comparison of Proposition \ref{gaplimit} twice. At each step the differentiated quadrature still has error $O(L^{-2})$ by smoothness, the lower derivatives have this accuracy by induction and the linear system has the same stochastic inverse. Thus the inverse contact moment per length times $g^2$ tends precisely to the deficit in Proposition \ref{thirdloss}.

For $L(E_a-E_0)>R$ the weight $(1+L(E_a-E_0))^{-2}$ is at most $1/(RL(E_a-E_0))$, so this part costs $O(1/R)$. The remaining excited states contribute $O_R(L^{-2})$ by Lemma \ref{zerocontact}. Take $L\to\infty$ and then $R\to\infty$. Momentum orthogonality separates the other modes, whose estimates in Theorem \ref{positivering} are uniform on the stated compact sets.
\end{proof}

A check on the normalization is available with just $2$ particles. Move the $2$ extreme Bethe numbers out by one place each. For $N=2$ let $\pm p,\pm q$ be the $2$ pairs of roots. In the relative coordinate $0\le x\le L$ the wave functions are proportional to $\cos(p(x-L/2))$ and $\cos(q(x-L/2))$. Evaluating at contact gives
$$|\langle a|C|0\rangle|=\frac{|\cos(pL/2)\cos(qL/2)|}{\sqrt{I(p)I(q)}},\qquad
 I(p)=\frac L2+\frac{\sin(pL)}{2p}$$
by direct normalization. The polynomial in \cite{PC} is $3(2\Delta)^2$, with divisor $6g$ before the factor $1/2$ for the local operator $\Psi^{\dagger\,2}\Psi^2/2$. Multiply by $L$ for the integrated operator. The formulas agree numerically for $L=2$ and $g=0.15,1,1.7254,4$ by \texttt{contact.py}.

For $2$ opposite holes we can calculate the limit.

\begin{samepage}
\begin{thm}\label{contactlimit}
Fix $r\ge1$ and move $I_{h_+}$ up by $r$ and $I_{h_-}$ down by $r$, where $N-r<h_+\le N$ and $1\le h_-\le r$. For each of these $r^2$ states,
$$L|\langle a|C|0\rangle|=2\pi\partial_g c+O_r(\log(2L)/L),\qquad
 \partial_g c=\frac{c(1-\alpha)}g$$
with the derivative taken at fixed density. Moreover for every continuous compactly supported $f$ we have
$$L^2\sum_{a\ne0}|\langle a|C|0\rangle|^2 f(L(E_a-E_0))
 \longrightarrow (2\pi\partial_g c)^2\sum_{r\ge1}r^2 f(4\pi rc)$$
as $L\to\infty$ at fixed $n,g$.
\end{thm}
\end{samepage}

\begin{proof}
Use the notation of Lemma \ref{zerocontact} and the dressed kernel $R$ of Theorem \ref{quantitative}. Put $Z_*=Z(Q)$, $\tau=2\pi r/Z_*$ and
$F(x)=R(x,Q)-R(x,-Q),~b=R(Q,-Q),~
 \varepsilon=\log(2L)/L.$
We suppress the dependence of constants on $r$. Write $k(x)_j=K(x-\lambda_j)$. Taylor expansion as in Theorem \ref{ff} gives
$$G_\lambda\delta=2\pi r(e_{h_+}-e_{h_-})+O_{\ell^1}(L^{-1}),\qquad
 L\Delta=4\pi rc+O(L^{-1}).$$
Indeed $L(G_\lambda^{-1}\lambda)_{h_\pm}=\pm c+O(L^{-1})$ by ground state quadrature. Also $L\delta_{h_\pm}=\pm\tau+O(L^{-1})$. Expanding $V$ yields
$$iL D(x)=L k(x)^t\delta+O(L^{-1})=\tau F(x)+O(L^{-1})$$
uniformly on bounded intervals. For the last equality use $A G_\lambda^{-1}k(x)= (R(\lambda_j,x))_j+O(L^{-2})$ in supremum norm by the quadrature of Theorem \ref{quantitative} and symmetry of the dressed kernel. In particular $F(u),F(w)$ are bounded away from zero by the phase bounds of Lemma \ref{zerocontact}.

Write $I=(h_+,h_-)$ for the holes and $J$ for the remaining indices. At $j\in J$ set $a_j=iD(\lambda_j)/(A_j\delta_j)$ with the continuous prescription. The phase identity gives $a_j=|V(\lambda_j)|(1+O(L^{-2}))=1+O(L^{-1})$. The product of these $a_j$ times the smooth double product in Lemma \ref{zerocontact} is $1+O(L^{-1})$ by the mixed second difference estimate of Theorem \ref{ff}, using $\sum|\delta_j|=O(L^{-1})$. The Cauchy product there is also $1+O(L^{-1})$. Indeed the pair corrections are $O(L^{-2}|j-k|^{-2})$ on $J$, $O(L^{-1}|j-k|^{-2})$ for one hole and $O(L^{-2})$ for the $2$ opposite holes.

Set $B={\rm diag}_{j\in J}(P_j/(A_j a_j))$ and $\mathcal D={\rm diag}_{h\in I}(iD(\lambda_h)/(\delta_h P_h))$. By spacing,
$$P_h=1+O(\varepsilon)\quad(h\in I),\qquad
 P_j=1+O\left(\varepsilon+\sum_{h\in I}|j-h|^{-1}\right)\quad(j\in J)$$
by isolating the hole factors in the product. Hence $\mathcal D=F(Q)1+O(\varepsilon)$ by oddness of $F$, and $\sum_{j\in J}|B_{jj}-1/A_j|=O(\varepsilon)$.

In $iT$ extract the row factors $a_j$ on $J$ and $P_h/A_h$ on $I$. Move the remaining diagonal weights $B,1$ from the left of the kernel to the right by similarity. Writing $K$ for the ground state matrix, the determinant left over equals
$$\det\begin{pmatrix}
 1-K_{JJ}B&-K_{JI}& k_J(w)\\
 -K_{IJ}B&\mathcal D-K_{II}& k_I(w)\\
 -k_J(u)^tB&-k_I(u)^t&1
\end{pmatrix}$$
by elimination of the last entry. Put $\mathcal B=1-K_{JJ}B$. Extending $B$ by zero at the holes changes $1-K A^{-1}$ by $O(\varepsilon)$ in maximum row sum norm. Since $A G_\lambda^{-1}$ is uniformly bounded, so is $\mathcal B^{-1}$. Moreover
$$\det \mathcal B\,\frac{\prod A_j}{\sqrt{\det G_\lambda\det G_\mu}}=1+O(\varepsilon).$$
Indeed changing one column weight at a time in the principal minor expansion costs in total at most $O(\varepsilon)\sum_{m\ge1} C^m m^{m/2}/(m-1)!$ by Hadamard's inequality. The original determinant is bounded below as in Theorem \ref{ff}, and $\log\det G_\mu-\log\det G_\lambda=O(L^{-1})$ by the trace norm estimate of Theorem \ref{quantitative}.

Eliminating $\mathcal B$ dresses the remaining kernel entries, since
$$K(x-y)+k_J(x)^t B \mathcal B^{-1}k_J(y)=R(x,y)+O(\varepsilon)$$
by the same inverse comparison and quadrature. The remaining determinant is therefore
$$\det\begin{pmatrix}
 -b&-b&R(Q,w)\\
 -b&-b&R(-Q,w)\\
 -R(u,Q)&-R(u,-Q)&1+R(u,w)-K(u-w)
\end{pmatrix}+O(\varepsilon)
 =-b F(u)F(w)+O(\varepsilon)$$
using reflection symmetry. The $2$ hole factors have product $(1+O(\varepsilon))/(L Z_*)^2$. The auxiliary factors cancel against $D(u)D(w)$. With the local normalization $1/g$ and the integration factor $L$ this gives
$$L|\langle a|C|0\rangle|=\frac{(4\pi rc)^2 b}{gZ_*^2\tau^2}+O(\varepsilon)
 =\frac{4c^2 b}g+O(\varepsilon).$$

To identify this constant, differentiate the dressing equation in $Q$ and in $x$, integrating by parts in the latter case. This gives
$$\partial_Q Z(x)=\frac{Z_*}{2\pi}(R(x,Q)+R(x,-Q)),\qquad
 Z'(x)=-\frac{Z_*}{2\pi} F(x).$$
Thus $d\log Z_*/dQ=b/\pi$. Differentiating $n=\int_{-Q}^Q Z(x)\,dx/(2\pi)$ gives $dn/dQ=Z_*^2/\pi=n/c$, since $\int_{-Q}^Q R(x,Q)\,dx/(2\pi)=Z_*-1$ by symmetry. Hence $1-\alpha=2cb/\pi$ from $c=\pi n/Z_*^2$. Homogeneity gives $g\partial_g c=c-n\partial_n c$, proving the first assertion.

Finally only momentum zero contributes. In a bounded scaled energy window the proof of Lemma \ref{zerocontact} gives $|\langle a|C|0\rangle|=O(L^{1-d})$ for $d$ holes, with boundedly many states. Only $d=2$ survives the rescaling. Equal momentum requires precisely the $2$ opposite moves by the same $r$, which proves the sum formula.
\end{proof}

The finer splitting involves the effective mass $m_*$ of nonlinear Luttinger theory. See Pereira et al. \cite{PS}, Imambekov and Glazman \cite{IG} and the proof for Galilean invariant integrable models by Matveev and Pustilnik \cite{MP}. Put $s=N-h_+$, $t=h_--1$.

\begin{samepage}
\begin{cor}\label{split}
For the states of Theorem \ref{contactlimit} put
$$\frac1{m_*}=\frac{u'(Q)}{Z_*}=\frac{1+\alpha}{2Z_*},\qquad \sigma_r=\frac{4\pi^2 r}{m_*}.$$
Then
$$L\big(L(E_a-E_0)-4\pi rc\big)=\sigma_r(r-1-s-t)+O_r(L^{-1}).$$
On this scale the limiting weights of the $r$-th contact line are $(2\pi\partial_g c)^2(r-|k|)$ at $\sigma_r k$ for $|k|<r$, with the same $L^2$ normalization.
\end{cor}
\end{samepage}

\begin{proof}
The endpoint identities in Proposition \ref{thirdloss} and Theorem \ref{contactlimit} give $u'(Q)=1-cR(Q,-Q)/\pi=(1+\alpha)/2$. Use the midpoint equations of Theorem \ref{quantitative} with right hand side $2\pi r(e_{h_+}-e_{h_-})$. Since $\sum|\delta_j|=O_r(1/L)$ the cubic remainder is still $O_r(L^{-2})$ in sum norm and the midpoint quadrature error is $O_r(L^{-2})$. Hence $L\Delta=2\pi r(u(m_{h_+})-u(m_{h_-}))+O_r(L^{-2})$. The midpoint at the right has the same first correction as before, and the negative of the left midpoint has that correction with $t$ replacing $s$. Use oddness of $u$ and count the pairs with $s+t=r-1-k$. States with more holes still have vanishing total weight on bounded windows about the line.
\end{proof}

For $g=n=1$ the first contact line has $L|\langle a|C|0\rangle|$ tending to $2.609371$. The values at $256,257$ atoms are $2.608995,2.608998$, the latter with a shared root at zero. For $r=2$ the predicted spacing $\sigma_2$ is $33.00057$ and the weights are in the ratio $1:2:1$. The programs \texttt{sharp.py} and \texttt{limits.py} check the splitting and amplitudes. Over all $14$ ordered pairs with $r\le3$ the maximum amplitude errors at $256,512,1024$ atoms are $0.116,0.058,0.029$ at this coupling.

We can now calculate the missing density weight at each fixed higher line.

\begin{samepage}
\begin{prop}\label{satellites}
Fix $n,g>0$ and integers $r,m\ge1$. Put $s=r+m$, $b=R(Q,-Q)$ and $\varepsilon=\log(2L)/L$. Move $I_{h_+}$ up by $s$ and $I_{h_-}$ down by $m$, with $N-s<h_+\le N$, $1\le h_-\le m$. For each of these $ms$ states,
$$L|\langle a|N_r|0\rangle|=\frac{r^2 b}{ms}+O_{r,m}(\varepsilon),\qquad
 y_a=2\pi c(r+2m)+O_{r,m}(L^{-1}).$$
In the momentum sector $2\pi r/L$ the fraction of the energy weighted sum from all states with $|y_a-2\pi c(r+2m)|<2\pi c$ is
$$\frac{r^2 b^2}{L^2 Z_*^2}\left(\frac1m+\frac1s\right)+O_{r,m}(\varepsilon/L^2).$$
\end{prop}
\end{samepage}

\begin{proof}
By the proof of Theorem \ref{ringfreq} the window contains boundedly many states. For large $L$ their ordered Bethe numbers have total positive and negative displacements $s,-m$. Indeed the difference of the two displacement magnitudes is $r$, while their sum determines $y_a/(2\pi c)$ up to $o(1)$. The possible sums are spaced by $2$. Pair roots as in Lemma \ref{zerocontact}, matching common Bethe numbers first. Use the density formula in the proof of Theorem \ref{ff} with auxiliary root at a hole $h$. Delete row and column $h$ of $1+U$. Absorbing $iD(\lambda_j)/(A_j\delta_j)$ into each remaining row gives
$$\frac{iD(\lambda_j)}{A_j\delta_j}{\bf1}_{j=k}
 -\frac{P_j}{A_j}(K_{jk}-K_{hk}).$$
The factors outside the determinant are the Gaudin ratio, the smooth product and the canceled Cauchy product of Lemma \ref{zerocontact}, times $2\pi r/(A_h|\delta_h|)$ for the integrated density. At fixed $N,L$, as $g\to\infty$ the shift at any common number is $4\pi r/(gL^2)+O(g^{-2})$ by the linear phase expansion, since $\sum\delta_j=2\pi r/L$. Also $iD(\lambda_j)=4\pi r/(gL)+O(g^{-2})$. Hence coincidences and zeros of these denominators are isolated by analyticity. The matched phase identity extends the canceled formula by continuity. With $d$ holes the minor bound of Lemma \ref{zerocontact} gives $O(L^{1-d})$ since $d-1$ holes remain. Both ends must have holes. Thus only $d=2$ contributes at leading order. Then one particle exits at each end. The displacement sums fix the two moves, giving $s$ choices at the right and $m$ at the left.

Write $\pm$ for $h_\pm$ and take $h=+$. The proof of Theorem \ref{contactlimit} with source $2\pi(s e_+-m e_-)$ gives the energy and
$$iL D(x)=\frac{2\pi}{Z_*}(sR(x,Q)-mR(x,-Q))+O(L^{-1}),\qquad
 L\delta_-=-2\pi m/Z_*+O(L^{-1}).$$
Thus $\mathcal D_{--}=R(-Q,-Q)-sb/m+O(\varepsilon)$. The product estimates there use only the absolute shift bounds and opposite ends. Extracting $a_j$ on $J$, $P_-/A_-$ at $-$ and moving $B$ to the right leaves the determinant
$$\det\begin{pmatrix}
 \mathcal B&-K_{J-}&{\bf1}\\
 -K_{-J}B&\mathcal D_{--}-K_{--}&1\\
 -K_{+J}B&-K_{+-}&1
\end{pmatrix}$$
by elimination of the last entry. Eliminating $\mathcal B$ dresses the kernel as before and gives in the last column
$$1+k_J(x)^t B\mathcal B^{-1}{\bf1}=Z(x)+O(\varepsilon)$$
by the same quadrature. The factor $\det\mathcal B$ cancels the Gaudin ratio to this accuracy. Hence
$$|\langle a|N_r|0\rangle|
 =\frac{r}{sLZ_*}\left(\left|\det\begin{pmatrix}
 -sb/m&Z_*\\-b&Z_*
 \end{pmatrix}\right|+O(\varepsilon)\right)$$
since $A_+\delta_+=2\pi s+O(L^{-1})$ and $P_-/A_-=(1+O(\varepsilon))/(LZ_*)$. The determinant has modulus $rbZ_*/m$. Squaring and summing over the $ms$ states, then multiplying by $2\pi c(r+2m)/(2\pi^2nr^2)$, gives the fraction since $cZ_*^2=\pi n$.
\end{proof}

At $j=r+2m$ the summed squared matrix elements are proportional at leading order to $r^4/(j^2-r^2)$, as in the finite XXZ chain calculation of Pereira et al. \cite[Eq. (6.10)]{PS}. The coefficients of $L^{-2}$ summed through $m=M$ give $2r^2 b^2\log M/Z_*^2+O_r(1)$. This agrees with the logarithm in Theorem \ref{quantitative}. The estimate at fixed $m$ alone does not justify taking $M$ of order $L$.

For the tight rubidium tube take $n=1$, $g=1.7254$. The program \texttt{two\_edges.py} computes $L|\langle a|N_r|0\rangle|$ for each pair of holes. The last two columns give the range of quadratic extrapolations in $1/N$ from $128,256,512$ atoms.
$$\begin{array}{cc|r|ccc}
r&m&\text{pairs}&\text{limit}&\text{minimum}&\text{maximum}\\ \hline
1&1&2&0.29188290&0.29188632&0.29188675\\
2&1&3&0.77835440&0.77836729&0.77837478\\
1&2&6&0.09729430&0.09729733&0.09729837\\
3&2&10&0.52538922&0.52540350&0.52544894
\end{array}$$
For $(r,m)=(3,2)$ the ten amplitudes at $64$ atoms still range from $0.46478$ to $0.56050$. All ten scaled amplitudes have the same limit.

\section{Comparison on the exterior}

Fix a compact interval $I$ in the subsonic exterior. We test
$$\widehat D_\ell(x)=\widehat\Pi(x)-2v(X)\widehat j(x)-(c(X)^2-v(X)^2)\widehat n(x),\qquad X=x/\ell$$
centered in the stationary state. Freezing these coefficients would add linear density and current terms. For $b=f'$ with $f$ smooth and supported in the interior of $I$, we seek $Q_\ell(b)\to0$ from shorter observations.

Take cells of length $L$ with $M=\ell/L\to\infty$ and a smooth partition $\sum_{i\in\mathbb Z}\theta(y-i)=1$ with $\theta$ supported in $(-1,1)$. Put
$$f_i(x)=\left.\frac d{dy}\big(\theta(y-i)f(y/M)\big)\right|_{y=x/L},\qquad
 b(x/\ell)=M\sum_i f_i(x).$$
Each cell test has integral zero. Write $\langle q_i\rangle=M^{-1}\sum_i q_i$ over the $O(M)$ active cells. Let $\mu_i$ be the fluctuation measure of $\int f_i(x)\widehat D_\ell(x)\,dx$ in laboratory frequency. For $\mu_i^0$ periodize $f_i$ on a ring of length $4L$ about $iL$. Use its boosted ground state with density and allowed boost nearest to $n(i/M),v(i/M)$ and its own constant coefficients in the stress.

Take $1\le T\le L$, $\delta=T/\ell$. For a time filter with Fourier transform $G$ in units of $T$ write
$$R_i(T;G)=\int|G(TE)|^2\,d\mu_i(E),\qquad R_i^0(T;G)=\int|G(TE)|^2\,d\mu_i^0(E).$$
Put $H(y)=\int_0^1e^{-t+ity}\,dt=(1-e^{-1+iy})/(1-iy)$. Then $|H(y)|\asymp(1+|y|)^{-1}$.
The choice of the time average matters. Put
$$h(t)=2e^{-2t}{\bf1}_{0<t<1/2},\qquad
 \psi_\delta=\frac{h*h+\delta h}{H(0)^2+\delta H(0)},\qquad
 G_\delta(y)=\widehat\psi_\delta(y)=\frac{H(y/2)^2+\delta H(y/2)}{H(0)^2+\delta H(0)}$$
where $\psi_\delta\ge0$ has integral one and is supported in $[0,1]$. In units of $T$, the jump at the start has size of order $T/\ell$. It supplies the high frequency weight in the stress test.

\begin{samepage}
\begin{thm}\label{short}
Take $L=\ell^\beta$, $T=\ell^\tau$ with $0<\tau\le\beta<1$ and $\beta+\tau>4/3$. For the derivative cells on the varying exterior suppose
$$\left\langle\big(R_i(T;G_\delta)-R_i^0(T;G_\delta)\big)_+\right\rangle=o(M^{-4}),
 \qquad M=\ell/L.$$
Then the positive stress test holds for $f'$. There is no separate current or late time hypothesis.
\end{thm}
\end{samepage}

\begin{proof}
For $0<\delta\le1$ one has the 2-sided estimate
$$|G_\delta(y)|\asymp(1+|y|)^{-2}+\delta(1+|y|)^{-1}.$$
Indeed $H(y/2)$ has argument of modulus at most $\pi/2+\arcsin(e^{-1})$ by its numerator and denominator. Thus $|H(y/2)+\delta|$ is comparable to $|H(y/2)|+\delta$ uniformly. In particular $(1+\ell|E|)^{-1}\le C|G_\delta(TE)|$ by using the first term for $T|E|\le1$ and the second for $T|E|>1$.

We claim that uniformly in the cells
$$R_i^0(T;G_\delta)\le C\left(
 \frac{\log(2L)}{L^2}\left(\frac LT\right)^3+
 \frac{\sqrt{\log(2L)}}{L}\left(\frac L\ell\right)^2\right).$$
For the square of the second term in the estimate of $|G_\delta|$ use
$$\frac{\delta}{1+T|E|}\le \frac{4L/\ell}{1+4L|E|}$$
and Corollary \ref{quantitativefilter}. For the first term it is important to lose only $3$ powers of $L/T$ despite the fourth power in the squared filter.

Indeed use the proof of that corollary at ring length $4L$. The selected states again cost $O_{\rm p}(L^{-2})$ in each nonzero mode since the new multiplier is bounded. For the other states of scaled energy $y$ in the rest frame and momentum index $r$ the stress multiplier satisfies
$$\frac{\left((y/p_r)^2-c^2\right)^2}{(1+(T/(4L))|y+vp_r|)^4}
 \le C(1+|r|)^d(L/T)^3 y$$
for a fixed $d$. For $y\le 2|vp_r|+1$ use the uniform gap, and above this interval use $s^3/(1+s)^4\le1$ for $s\ge0$. The missing first moment of Theorem \ref{quantitative} now suffices. For $|r|>(4L)^{1/100}$ use the full first moment in this inequality and rapid Fourier decay. There is no constant mode.

Multiplying the $2$ ring bounds by $M^4$ costs respectively
$$C\ell^{4-3\beta-3\tau}\log(2L),\qquad C\ell^{2-3\beta}\sqrt{\log(2L)}$$
which tend to zero since $\beta+\tau>4/3$ and $\beta\ge\tau$. Therefore $M^4\langle R_i(T;G_\delta)\rangle\to0$. Apply the filter to the identity $b(x/\ell)=M\sum_i f_i(x)$ in the actual gas. The lower bound for $|G_\delta|$ and the triangle inequality bound the required squared norm by
$$C M^2\left(\sum_i R_i(T;G_\delta)^{1/2}\right)^2\le C' M^4\langle R_i(T;G_\delta)\rangle$$
without any assumption of independence between the cells.
\end{proof}

At $L=\ell^{9/10}$, $T=\sqrt\ell$ the required error is $o(\ell^{-2/5})$. Any $1/3<\tau<1$ is possible for $\beta$ close enough to one. Equivalently test $\langle R_i(T;G_\delta)\rangle=o(M^{-4})$ directly.

\section{Equal time fluctuations}

Write $N_\ell(h),J_\ell(h)$ for centered density and current integrals on the stationary vector and $L_\ell$ for the generator in scaled time. Conservation gives
$$iL_\ell N_\ell(h)=J_\ell(h'),\qquad
 B_\ell(f')=iL_\ell J_\ell(f)+N_\ell(V'f-Af')-2J_\ell(vf')$$
with $A=c^2-v^2$, weakly on vectors of bounded spectral support.
We replace a current fluctuation by a complex density fluctuation whose time derivative is known exactly.

\begin{samepage}
\begin{prop}\label{staticpair}
For a smooth real $f$ of compact support on the open exterior it suffices to find smooth complex density tests $h_j$ such that
$$\begin{aligned}
 \lim_{j\to\infty}\limsup_{\ell\to\infty}\|J_\ell(f)-N_\ell(h_j)\|&=0,\\
 \lim_{j\to\infty}\limsup_{\ell\to\infty}
 \|J_\ell(h_j'-2vf')+N_\ell(V'f-Af')\|&=0
\end{aligned}$$
to obtain the positive test for $b=f'$. Here $h_j$ can use the whole gas provided the stated vectors and the continuity equation exist. The same assertion holds with periodic tests on a circle.
\end{prop}
\end{samepage}

\begin{proof}
Subtract $iL_\ell N_\ell(h_j)$ from the current derivative and add back $J_\ell(h_j')$. After spectral weighting the triangle inequality gives the sum of the $2$ error norms since $|\lambda|/(1+|\lambda|)\le1$. Take the limits in order.
\end{proof}

We give a case where one can construct the test exactly, even with a nonconstant density and a nonzero current. Work on the circle $\mathbb R/\mathbb Z$ in $X$, of physical length $\ell$. Take smooth $n>0,v$ with $nv$ and $v^2/2+\mu(n)+V$ constant and assume $|v|<c$ everywhere. Put
$$H=\begin{pmatrix}c^2/n&v\\ v&n\end{pmatrix},\qquad
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 D=-iR\partial_X,\qquad K=H^{1/2}D H^{1/2}$$
on the space of square integrable columns. Thus $H$ is uniformly positive. The operator $K$ with domain $H^1$ is selfadjoint. Indeed it is symmetric, and the adjoint equation in distributions requires $D H^{1/2}u\in L^2$, hence $u\in H^1$. Its resolvent is compact by the compact inclusion of $H^1$ in $L^2$. Write $P_+,P_-,P_0$ for its projections on positive, negative and zero spectrum.

For $x=(x_1,x_2)^t$ define
$$\mathcal F_\ell(x)=N_\ell(x_1-vx_2/n)+J_\ell(x_2/n)$$
so that the tests of density and current are respectively $(h,0)^t$ and $(vf,nf)^t$. Our static hypothesis is that
$$\lim_{\ell\to\infty}\|\mathcal F_\ell(H^{1/2}u)\|=0\qquad(P_+u=0)$$
for every smooth complex column $u$ in the indicated subspace, including the zero modes. This is the vanishing part of the acoustic ground state covariance. It involves only equal time second moments of the original quantum gas.

\begin{samepage}
\begin{thm}\label{graph}
Under this static hypothesis the positive spectral test holds for every smooth periodic $b$ of mean zero. If the stationary densities and currents also converge in distributions to $n,nv$, then for all smooth complex $x$ we have
$$\lim_{\ell\to\infty}\|\mathcal F_\ell(x)\|^2
 =\||K|^{1/2}P_+H^{-1/2}x\|^2$$
and in particular the integrated density variances stay bounded.
\end{thm}
\end{samepage}

\begin{proof}
We first prove that for any smooth column $x$ there exists a smooth $h$, unique up to constants, such that
$$P_+H^{-1/2}(h,0)^t=P_+H^{-1/2}x$$
on the circle. We include the regularity argument because a mere approximation in the norm of the fluctuation need not approximate its time derivative.

Write $K=-iM\partial_X+M_0$ with $M=H^{1/2}RH^{1/2}$ and $M_0$ smooth. The eigenvalues $m_\pm=v\pm c$ of $M$ have opposite signs. Integer Sobolev norms of order $s\ge0$ are equivalent to $\|(1+|K|)^s u\|$ by induction using invertibility of $M$. Consequently the spectral projections preserve smoothness. The equivalence for all real orders follows by interpolation and duality.

Put $a=H^{-1/2}(1,0)^t$ and let $a_\pm$ be its pointwise projections onto the $2$ eigenlines of $M$. Both are nonzero since $a^*Ma=0$. Define smooth matrices
$$Q_\pm=\frac{a_\pm a_\mp^*}{|a_\mp|^2},\qquad Q=Q_++Q_-$$
so $Qa=a$. We claim that $P_- Q P_-$ maps $H^s$ to $H^{s+1/2}$ for every $s\ge0$.

Indeed for either $Q_1=Q_\pm$ put $\eta=-m_\pm/m_\mp>0$. The first derivatives cancel in $K Q_1+\eta Q_1 K=B$ where $B$ is smooth multiplication. For normalized eigenvectors $e_j,e_k$ of $K$ with eigenvalues $-\lambda_j,-\lambda_k<0$ set $r=(\lambda_j+\eta\lambda_k)^{-1}$. Multiplying the identity by $r$ and moving $K$ to the left gives
$$\langle Q_1 e_k,e_j\rangle
 =-\langle (rB-iMr'Q_1)e_k,e_j\rangle$$
by $[K,r]=-iMr'$. Let $E_J,E_L$ project onto the negative eigenvalues with moduli in $[J,2J)$ and $[L,2L)$ for dyadic $J,L$. Then $\|E_J Q_1 E_L\|\le C/(J+L)$ as an operator norm. To see this, write the matrix on the right as a function of $X,\lambda_j/J,\lambda_k/L$. Cut off the last $2$ variables smoothly inside $(1/2,3)$, keeping $[1,2]$ unchanged, and expand in a Fourier series of period $4$. Every derivative in those $2$ variables is bounded uniformly in $X$ by a constant times $(J+L)^{-1}$ since $\eta$ is bounded below. Thus the supremum norms of the Fourier coefficients sum to at most $C/(J+L)$. Each term between the $2$ projections is multiplication by a coefficient between $2$ diagonal unitary factors, proving the bound.

For every positive integer $p$ there is also the bound $C_p\min(J/L,L/J)^p$, by the integer norm equivalence applied to multiplication by $Q_1$ and its adjoint. Here the nonempty blocks have a positive lower bound on $J,L$ by discreteness. Taking the geometric mean of the bounds gives
$$J^{s+1/2}L^{-s}\|E_J Q_1 E_L\|\le C_s\min(J/L,L/J)$$
by choosing $p$ sufficiently large. Summing this geometric kernel on the dyadic indices proves the claim.

Now let $W h=P_+a h$. For $w=ah=Qw$ we have $P_- w=P_- QP_- w+P_- Q(W h+P_0 w)$ where $P_0$ has smooth finite dimensional range. If $W h$ is smooth and $h\in L^2$, iteration makes $w$ and hence $h$ smooth. If $Wh=0$, then $\langle Kw,w\rangle=0$ by the definition of $a,D$, so $w\in\ker K$ and $h$ is constant. The range of $W$ is closed. Otherwise there are mean zero $h_j$ of norm $1$ with $W h_j\to0$. The last identity and compactness of $P_- QP_-$ give a convergent subsequence of $a h_j$, contradicting the kernel assertion.

To prove surjectivity onto the positive space take $u=P_+u$ orthogonal to the range. Then $H^{-1/2}u=(0,f)^t$. Since $\ker K$ consists of $H^{-1/2}$ times constant columns, $f$ has mean zero. Inverting on the orthogonal complements of the kernels gives
$$\langle K^{-1}u,u\rangle=\langle D^{-1}(0,f)^t,(0,f)^t\rangle=0$$
because $D^{-1}$ interchanges the components. Thus $u=0$. This proves the smooth representation.

Put $G_0=HR\partial_X$. Then $H^{-1/2}G_0=iK H^{-1/2}$, so $P_+H^{-1/2}x=0$ implies $P_+H^{-1/2}G_0 x=0$. Take $x=(vf,nf)^t-(h,0)^t$ with $h$ as constructed. The stationary equations give
$$G_0 x=(Af'-V'f,0)^t+(v,n)^t(2vf'-h')$$
by direct differentiation. Thus the static hypothesis applied to $x,G_0x$ supplies both estimates of Proposition \ref{staticpair} with this one $h$.

Finally the equal time commutator gives
$$\|\mathcal F_\ell(x)\|^2-\|\mathcal F_\ell(\bar x)\|^2\longrightarrow\langle Dx,x\rangle$$
under the stated convergence of the means. Indeed for the uncentered operators $[N_\ell(f),J_\ell(h)]=iN_\ell(hf')/\ell$ and $[J_\ell(f),J_\ell(h)]=-iJ_\ell(fh'-hf')/\ell$. Substitution cancels the velocity terms, leaving $i\int(x_2\overline{x_1'}-\overline{x_2}x_1')\,dX$. Conjugation reverses the sign of $K$, so for $x=H^{1/2}P_+u$ the second norm vanishes in the limit. The remaining spectral components vanish by hypothesis, giving the formula.
\end{proof}

The static hypothesis still requires proof for a chosen family of microscopic states. Also the positive matrix $H$ degenerates at a sonic point. A subsonic circle obtained by continuing a piece of the exterior has its own equal time correlations. Applying its covariance to the scattering state would require a comparison of these correlations.

One can see the effect of spatial variation directly in the density test. Denote by $Sf$ the unique mean zero $h$ constructed in the proof of Theorem \ref{graph} for $x=(vf,nf)^t$. This operator is defined by the acoustic problem for any smooth periodic subsonic background. We do not need a microscopic assumption to compute its first correction at large Fourier index.

\begin{samepage}
\begin{prop}\label{graphcorrection}
For $\xi=2\pi p$ with $p$ a positive integer tending to infinity and $a$ a fixed smooth amplitude on the circle, we have
$$S(a e^{i\xi X})=e^{i\xi X}\left(wa+\frac{wl a}{i\xi}\right)+O_{L^2}(\xi^{-2}),\qquad
 l=\frac{q'}q=\frac{1-\alpha}{2}\frac{n'}n$$
with $w=v+c$ and $q=\sqrt{n/c}$. In particular the first correction is nonzero wherever $a n'\ne0$ at finite positive coupling.
\end{prop}
\end{samepage}

\begin{proof}
Put $E=e^{i\xi X}$, $x_\pm=(\pm c,n)^t$, $u_\pm=H^{-1/2}x_\pm$ and $d=(n'/n+c'/c)/2$. Since $x_\pm'=d x_\pm+l x_\mp$ and $HRx_\pm=m_\pm x_\pm$, we have
$$K(Eu_\pm b)=E\left(\xi m_\pm u_\pm b-i m_\pm u_\pm(b'+db)-i m_\mp u_\mp lb\right)$$
for smooth $b$. Write $m_+=w$, $m_-=z$. Take a normalized positive eigenvector $e_j$ with eigenvalue $\lambda$ and put $r=\lambda-\xi z$. The function $1/r$ and its first $2$ derivatives are $O((\lambda+\xi)^{-1})$ since $z<0$ is bounded away from zero.

Pair the minus equation with $e_j$ using $b=a/r$. We get
$$\langle Eu_-a,e_j\rangle
 =-i\langle E w u_+l a/r,e_j\rangle+O((\lambda+\xi)^{-2})$$
because the other term has the form $\langle Eu_-b_1,e_j\rangle$ with $\|b_1\|_{C^1}=O((\lambda+\xi)^{-1})$, and we can use the minus equation once more with $b=b_1/r$. In the displayed term replace $1/r$ by $1/(2c\xi)$. Their difference is $(\xi w-\lambda)/(2c\xi r)$. By the plus equation with $b=wl a/(2c\xi r)$ the resulting error is $O(1/(\xi(\lambda+\xi)))$.

Set $h_*=E(wa+wl a/(i\xi))$. Since $u_+-u_-=2cH^{-1/2}(1,0)^t$, the positive spectral coefficients of
$$H^{-1/2}\big((v,n)^t E a-(h_*,0)^t\big)
 =E\left(u_-a+\frac{i wl a}{2c\xi}(u_+-u_-)\right)$$
are all $O(1/(\xi(\lambda+\xi)))$ by cancellation. To sum the errors put $\tau=\lambda/(\lambda+\xi)$. Then
$$\frac1r=\frac1\xi\frac{1-\tau}{\tau-(1-\tau)z}$$
with a smooth last factor even at the endpoints $0,1$. Each error coefficient after the $2$ minus substitutions and the plus substitution is a sum of terms
$$\xi^{-2}\langle E b(\tau_j,\cdot),e_j\rangle,\qquad
 \tau_j=\lambda_j/(\lambda_j+\xi)$$
where $b$ and its first $\tau$ derivative are bounded uniformly on the closed strip. Indeed the twice substituted minus term contains $2$ factors $1/r$ or their spatial derivatives. The plus term and the remaining minus term each contain $1/\xi$ times one such factor. Spatial derivatives here act only on the amplitudes.

For $F_j(t)=\langle E b(t,\cdot),e_j\rangle$ the one dimensional Sobolev bound and Bessel's inequality give
$$\sum_j|F_j(\tau_j)|^2\le C\int_0^1\sum_j(|F_j(t)|^2+|F_j'(t)|^2)\,dt
 \le C\int_0^1(\|b(t,\cdot)\|_2^2+\|\partial_t b(t,\cdot)\|_2^2)\,dt.$$
Thus the projected error is $O(\xi^{-2})$ in norm. By the bounded inverse of $W$ on mean zero functions and rapid decay of the mean of $h_*$ this proves the formula.
\end{proof}

We can also test a proposed density map $S_0$ directly. Assume fixed particle number, $n_\ell\to n>0$ in distributions and bounded fluctuations on fixed smooth density and current tests. Let $S_0$ be linear on smooth complex functions with $\|J_\ell(f)-N_\ell(S_0 f)\|\to0$ for every $f$.

\begin{samepage}
\begin{prop}
Under these assumptions the positive stress test holds for every periodic derivative if and only if
$$S_0((S_0 f)'-2vf')=Af'-V'f$$
modulo constants for every smooth $f$.
\end{prop}
\end{samepage}

\begin{proof}
For the difference $r$ of the two sides the conservation laws reduce the test to $(1+|L_\ell|)^{-1}N_\ell(r)\to0$. This holds for constants and implies $N_\ell(r)\to0$ by Cauchy-Schwarz since $L_\ell N_\ell(r)=-iJ_\ell(r')$ is bounded. Densities commute, so each real component $h$ gives $N_\ell(h)\to0$. The commutator with $J_\ell(h')$ yields $\int n|h'|^2=0$.
\end{proof}

Put $E=e^{i\xi X}$. Suppose $E^{-1}S_0(Ea)=wa+D_1a/(i\xi)+O(\xi^{-2})$ in all smooth norms uniformly on bounded smooth families, with $D_1$ a smooth multiplier. Substitution gives the difference
$$E\big((ww'+V'+2cD_1)a+O(\xi^{-1})\big)$$
since $w^2-2vw=A$. A bounded constant times $\bar E$ tends weakly to zero, forcing $D_1=wl$ by stationarity. Thus $vf+c\,{\rm sign}(-i\partial_X)f$ fails for varying density at finite coupling, even after changing finitely many modes with smooth outputs. Indeed rapid Fourier decay gives $D_1=0$ for all these maps.

For the tight tube of \cite{VI} take $g=1.7254$, $n=1+0.2\cos(2\pi X)$, $v=-0.4/n$ and $V=-v^2/2-\mu(n)$. The Mach number ranges from $0.2575$ to $0.4860$. At mode $16$ the correction reduces $\|SE-wE\|_2=0.00146007$ to $0.00003145$. The program \texttt{exterior.py} fits $c$ at $24$ densities by a degree $18$ Chebyshev polynomial and solves for $SE$ by Fourier differentiation and positive spectral projection. Grid sizes and quadrature orders $(129,48),(193,80)$ give the same displayed digits.

\subsection*{A local equal time test}

On the subsonic circle of Theorem \ref{graph} the map $S$ can be nonlocal. Instead we can sum real variances on short intervals.

Write $Z_\ell u=\mathcal F_\ell(H^{1/2}u)$ and $\mathcal Q_\ell(u)=\|Z_\ell u\|^2$. Assume a polynomial bound $\|Z_\ell u\|\le C\ell^a\|u\|_{H^p}$ for some fixed $a,p\ge0$. At fixed particle number $N=O(\ell)$ and mean kinetic energy $T_0=O(\ell)$ one can take $a=1,p=2$. Indeed before centering the bounds for density and current are $N\|f\|_\infty$ and
$$\sqrt{2NT_0}\|f\|_\infty+\frac{N}{2\ell}\|f'\|_\infty$$
by Cauchy-Schwarz in the particle index and the symmetrized current formula.

Take a real even Schwartz function $\phi$ with $\phi(0)=1$ and smooth compactly supported Fourier transform. Let $A_U=\phi(K/U)$, $U\ge1$. With $\varepsilon_1,\varepsilon_2$ the coordinate columns define
$$\begin{aligned}
 T_\ell(U)&=\int_0^1\sum_{j=1}^2 \mathcal Q_\ell(A_U(\cdot,Y)\varepsilon_j)\,dY,\\
 C_\ell(U)&=\sum_{\lambda>0}\phi(\lambda/U)^2
 \big(\mathcal Q_\ell(e_\lambda)-\mathcal Q_\ell(\bar e_\lambda)\big)
\end{aligned}$$
where $A_U(X,Y)$ denotes the kernel, and $e_\lambda$ are orthonormal eigenvectors of $K$, with multiplicity understood. The second quantity uses only the mean density and current by the exact commutators in Theorem \ref{graph}. For means exactly $n,nv$ it is
$$C(U)=\frac12{\rm Tr}\big(|K|\phi(K/U)^2\big)$$
since conjugation interchanges the signs of the spectrum. For varying microscopic means we use $C_\ell(U)$ itself.

The kernel is real by evenness and vanishes at distances greater than $C/U$. Indeed for $\partial_t u=iKu$ the identity $\partial_t|u|^2=\partial_X(u^*H^{1/2}RH^{1/2}u)$ gives propagation speed at most $\max_X\max(|w|,|z|)$ by integration on cones. Apply Fourier inversion to $\phi$. This bound concerns only the auxiliary acoustic equation.

The kernel divided by $U$ has uniformly bounded derivatives of each order in $U(X-Y)$. Indeed $e_\lambda'=i\lambda(H^{1/2}RH^{1/2})^{-1}e_\lambda+B e_\lambda$ with smooth $B$. The first term preserves length, giving $\|e_\lambda\|_\infty\le C$ by normalization and derivative bounds $C_j(1+|\lambda|)^j$ by iteration. The spectral space for $[-t,t]$ has dimension $O(1+t)$ since $\|u\|_{H^1}\le C(1+t)\|u\|_2$ makes projection onto Fourier indices $|k|\le 2C(1+t)$ injective. Sum the differentiated series.

\begin{samepage}
\begin{thm}\label{localtrace}
Put $U=\ell^\rho$ with $0<\rho<1$. If
$$T_\ell(U)\le C_\ell(U)+o(1)$$
then the static hypothesis of Theorem \ref{graph} holds. Equivalently the required upper error in the integrated variances with kernel $A_U/U$ is $o(U^{-2})$.
\end{thm}
\end{samepage}

\begin{proof}
Complete the positive eigenvectors by their conjugates and a real basis at zero. Parseval in $Y$ gives exactly
$$d_\ell=T_\ell(U)-C_\ell(U)
 =2\sum_{\lambda<0}\phi(\lambda/U)^2 \mathcal Q_\ell(e_\lambda)
   +\sum_{\lambda=0}\mathcal Q_\ell(e_\lambda).$$
The polynomial bound justifies the kernel calculation for each fixed $\ell$. In particular $d_\ell\ge0$. Choose $b>0$ with $|\phi|\ge1/2$ on $[-b,b]$. For $P_+u=0$ we obtain
$$\|Z_\ell u\|\le 2\sqrt{d_\ell}\|u\|_2+C_s\ell^a U^{-s}\|u\|_{H^{p+s}}$$
by Cauchy-Schwarz on $[-bU,0]$ and Sobolev norm equivalence on the lower tail. Take $s>a/\rho$. This proves the assertion.
\end{proof}

For the uniform ground state with an allowed subsonic boost we can check the trace condition by the Bethe estimates. Use the actual constant coefficients, staying in a compact subsonic range. The zero modes have zero variance. For $r>0$ the negative acoustic eigenvector in that mode gives, up to a bounded scalar, the fluctuation of $J_r-(v+c)N_r$, using Fourier indices for both integrals. By continuity its squared norm is
$$\sum_a (y_a/p_r-c)^2 b_a$$
in the notation of Theorem \ref{ringfreq}. Negative indices give the same estimate by reflection in the rest frame. The selected states and the remaining second moment in Corollary \ref{quantitativefilter} bound this by $O_{\rm p}(\sqrt{\log(2\ell)}/\ell)$ for $r\le\ell^{1/100}$. All larger indices have polynomial bounds by the first and third moments and the gap. Since $|\lambda|$ is comparable to $|r|$ there is some fixed $D$ such that
$$d_\ell\le C U^D\sqrt{\log(2\ell)}/\ell+O_b(\ell^{-b})$$
for $0<\rho<1/100$. Thus $d_\ell\to0$ for $\rho<\min(1/100,1/D)$. Restricting the centers to a subinterval couples the spectral spaces through the cutoff, so this argument does not pass directly to the exterior.

\section{The line and the sonic point}

Replacing a current by density tests can require measurements on both sides of the sonic point. We work on the entire line with the smooth profiles $n,v,c$ constant near both ends. Write $T(x)$ for limiting equal time fluctuation vectors, with
$$x=(h,k)^t,\qquad N(h)=T(h,0),\qquad J(f)=T(vf,nf)$$
where the entries of a column are also used as arguments of $T$. Thus $T$ is complex linear on smooth compactly supported columns, and the Gram matrices of $\mathcal F_\ell(x)$ converge to those of $T(x)$. Take the closed complex span as the Hilbert space $\mathcal K$. Write $(u,y)=Re\,\langle u,y\rangle$ for the real scalar product.

We assume the canonical commutators of the density and velocity. In particular for real tests the density vectors have real pairings and
$$2|Im\,\langle N(h),T(0,k)\rangle|=\left|\int h'k\right|,\qquad
 2|Im\,\langle N(h),J(f)\rangle|=\left|\int n h'f\right|$$
as follows from the equal time calculation in Theorem \ref{graph}. Let $\mathcal L$ be the closed real span of real density vectors. Thus $\mathcal L$ and $i\mathcal L$ are orthogonal as real spaces. Let $\mathcal L_+,\mathcal L_-$ denote the corresponding closed real spans using tests supported in the open right and left half-lines.

\begin{samepage}
\begin{thm}\label{bothsides}
Suppose $\|T(x)\|\le C_I\|x\|_{H^{1/2}(\mathbb R)}$ on tests supported in each fixed compact interval $I$. For every $r>0$ there is a real test $f$ supported in $(0,r)$ with
$$J(f)\notin\mathcal L_+\oplus i\mathcal L_+$$
even when the approximating density tests may use the whole right half-line.
\end{thm}
\end{samepage}

\begin{proof}
Suppose the contrary for some $r$, and write $P_+$ for the real orthogonal projection onto $\mathcal L_+$. For these $f$, $P_+iJ(f)$ is orthogonal to $\mathcal L_-$ since $iJ(f)$ is orthogonal to it by the commutator and the removed part is in $i\mathcal L_+$. For $f$ supported on the left the projection is zero by the same commutator.

These facts imply $P_+iJ(f)\perp\mathcal L_-$ for every real smooth test in $(-r,r)$. Indeed let $\chi$ be smooth, compactly supported there and equal to one near zero. Put
$$\chi_j(X)=\frac1j\sum_{k=1}^j\chi(2^k X)$$
so $\chi_j(0)=1$ but $\|\chi_j\|_{H^{1/2}}\to0$. For the homogeneous squared norm the Fourier cross terms before division by $j^2$ are bounded by $C2^{-|k-l|}$ by scaling and rapid Fourier decay. The ordinary $L^2$ norms also tend to zero. Thus $f(1-\chi_j)\to f$ in $H^{1/2}$ and each approximant splits across the $2$ open sides.

Choose $h$ smooth of compact support and equal to one on $[-r,r]$. Write $h_j=h(1-\chi_j)=h_{+,j}+h_{-,j}$ by this splitting. For any test $f$ in $(-r,r)$ we obtain
$$\left|\int n h_{+,j}'f\right|=2|(P_+iJ(f),N(h_j))|
 \le 2\|J(f)\|\|N(h_j)\|$$
by the orthogonality just proved. The derivative on the left tends in this interval to the unit mass at zero, while $N(h_j)\to N(h)$. Thus $n(0)|f(0)|\le C\|f\|_{H^{1/2}}$, contradicted by $f=\chi_j$.
\end{proof}

This obstruction concerns the replacement of the current by density tests in norm. It does not prevent the use of exterior stress tests. It uses neither purity nor time evolution and in fact holds at any cut with positive density.

\subsection*{A criterion on the whole line}

Microscopic stationarity already gives one equal time identity,
$$\langle J(h'),N(k)\rangle+\langle N(h),J(k')\rangle=0$$
since $iL_\ell N_\ell(h)=J_\ell(h')$ and $iL_\ell$ is skew adjoint. For an exterior test $f$ put $Y_f=J(f),~Z_f=N(Af'-V'f)+2J(vf').$ Consider the additional identity
$$\langle Z_f,N(k)\rangle+\langle J(f),J(k')\rangle=0
 \qquad(k\in C_c^\infty(\mathbb R)).$$
Here $k$ may cross zero. The imaginary part for real $f,k$ follows from the limiting commutators. The real part requires a separate estimate. It compares current correlations with density and mixed correlations, without a time derivative.

In fact the identity is necessary for the positive stress test for $f'$. The left hand side is the limit of $-\langle B_\ell(f'),N_\ell(k)\rangle$ by the conservation laws. This pairing is bounded in modulus by $Q_\ell(f')^{1/2}\big(\|N_\ell(k)\|+\|J_\ell(k')\|\big)$ using spectral cutoffs if needed. The last $2$ norms stay bounded by convergence of the Gram matrices. This proves necessity even for a mixed state.

For the converse assume that $\mathcal K=\mathcal L\oplus i\mathcal L$ as real Hilbert spaces. Equivalently every current vector is in the closed complex span of the densities. This concerns the limiting fluctuations. Purity of each microscopic vector by itself does not give the assumption.

\begin{samepage}
\begin{thm}\label{linegraph}
Assume the density decomposition and the global bound $\|T(x)\|\le C\|x\|_{H^{1/2}}$. For spatial shifts $S_t x(X)=x(X+t)$ suppose
$$\|T(S_t x)\|\le(1+C|t|)\|T(x)\|$$
for real columns and sufficiently small $|t|$. Then the positive stress test for the derivative of a given real smooth compact exterior test $f$ is equivalent to the equal time identity for $Y_f,Z_f$ against all densities. The equivalence holds also for tests across the sonic point if the microscopic laws and the stationary profile hold there.
\end{thm}
\end{samepage}

\begin{proof}
Let $P$ be the real orthogonal projection onto $\mathcal L$. Translations give bounded invertible real operators $U_t$ on the real closure of the real test vectors. This closure contains $\mathcal L$ and every $Y_f$. One has $U_t\mathcal L=\mathcal L$ and $\|U_t^*U_t-1\|=O(|t|)$ by the bounds in both directions. Thus $\|PU_t-U_tP\|=O(|t|)$ by pairing $U_t\mathcal L^\perp$ with $U_t\mathcal L$ inside this closure. For a real smooth test vector $Y=T(x)$ we obtain $\|(U_t-1)P Y\|=O_Y(|t|)$ by the global bound on the translated test. For $P(iY)$ we use the commutator directly. For $k$ real we have $(U_t P(iY),N(k))=(iY,N(S_{-t}k))+O_Y(|t|\|N(k)\|)$ since $U_t^*=U_{-t}+O(|t|)$. The pairing $(iY,N(k))$ is integration of $k$ against the derivative of a fixed smooth compact function, up to a constant factor. Changing $k$ to $S_{-t}k-k$ costs at most $C_Y|t|\|k'\|_{H^{-1/2}}$. Use $\|k'\|_{H^{-1/2}}\le C\|N(k)\|$ by the commutator.

Let $u$ be either projection and approximate it by real density vectors $N(h_j)$. The last derivative bound shows $h_j'\to d$ in $H^{-1/2}$. The bound for $(U_t-1)u$ shows the difference quotients of $d$ are bounded in $H^{-1/2}$, so $d'\in H^{-1/2}$ and $d\in H^{1/2}$ by Fourier transformation. We can now arrange
$$N(h_j)\to u,\qquad h_j'\to d\quad\text{in }H^{1/2}$$
where the indicated Sobolev norm concerns the second limit. Indeed convolve the tests with a fixed smooth compact approximate identity. For fixed smoothing the derivatives converge in the stronger norm, while the density vectors converge to the same average of translates of $u$. Let the smoothing tend to zero and take a diagonal sequence.

Take $Y=J(f)$ for real $f$. Since $Y=P Y-iP(iY)$, combining the $2$ sequences gives complex tests $h_j$ with $N(h_j)\to Y$ and $J(h_j')$ convergent. For every $k$, microscopic stationarity identifies the pairing of the latter limit with $N(k)$ as $-\langle Y,J(k')\rangle$. By the proposed equal time identity this is $\langle Z_f,N(k)\rangle$. Density of the complex span gives $J(h_j')\to Z_f$. The $2$ approximations in Proposition \ref{staticpair} hold by convergence of the Gram matrices at each fixed $j$. This proves sufficiency.
\end{proof}

No positive acoustic energy on the supersonic half-line has been assumed. In particular no extension of $H^{1/2}$ through the horizon occurs in this argument. Only the identity against densities is needed, even for the current equation.

\subsection*{A rate for the local variances}

We make this criterion quantitative. In this calculation $T$ in $T(x)$ continues to denote the limiting map and $T$ in a time filter denotes its laboratory duration. Strengthen the real shift bound by requiring $D_t=U_t^*U_t$ to be twice continuously differentiable in operator norm near zero on the real closure used in the proof. Write
$$\mathcal B(x)^2=\|T(Re\,x)\|^2+\|T(Im\,x)\|^2+\|x'\|_2^2.$$
Use actual microscopic covariances through the upper comparison
$$\|\mathcal F_\ell(x)\|^2\le\|T(x)\|^2+\varepsilon_\ell\mathcal B(x)^2$$
for all smooth compact complex columns, with $0\le\varepsilon_\ell\to0$. This uniform assumption includes approximants whose supports can grow. In fact the comparison will only be used on differences between currents and densities and their differentiated tests. The derivative on the right permits larger errors at high spatial frequencies.

\begin{samepage}
\begin{thm}\label{linecells}
Assume the hypotheses of Theorem \ref{linegraph}, the preceding bounds and the equal time identity for all exterior $f$. In the derivative cells of Theorem \ref{short} one has
$$M^4\langle R_i(T;G_\delta)\rangle\le C_f\varepsilon_\ell M^3(\ell/T)^2\qquad (1\le T\le L).$$
In particular $\varepsilon_\ell=O(\ell^{-\eta})$ with any $\eta>0$ suffices for $L=T=\ell^\beta$ when $\max(2/3,1-\eta/5)<\beta<1$.
\end{thm}
\end{samepage}

\begin{proof}
First we give the regularity estimate used in choosing the approximants. For $u=P Y_f$ or $P(iY_f)$ and $j=0,1,2$ one has
$$\left\|\partial_t^j U_t u|_{t=0}\right\|\le C\|f\|_{H^{j+1/2}}.$$
Indeed $U_t u$ belongs to $\mathcal L$ and solves on that space $(D_{-t} U_t u,N(k))=(u,N(S_{-t}k)).$ The compression of $D_{-t}$ is uniformly invertible near zero with twice differentiable inverse. For the first projection the right hand side is $(D_{-t}U_tY_f,N(k))$, with the required derivative bounds from translation of the smooth test. For the second it is, up to sign, half the pairing of $S_t(nf)$ with $k'$. Use the commutator bound on $k'$ once more.

Consequently the limiting derivative $d$ for each projection satisfies
$$\|d\|_{H^{j-1/2}}\le C\|f\|_{H^{j+1/2}},\qquad j=0,1,2$$
since the continuous map $N(h)\mapsto h'$ into $H^{-1/2}$ intertwines translations. These maps from $f$ to $d$ are real linear, defined for tests on the whole line. Interpolation gives $\|d\|_2\le C\|f\|_{H^1}$ and $\|d'\|_2\le C\|f\|_{H^2}$. The mollification argument now provides $h_j$ with derivatives converging in $H^{3/2}$.

Put $G_0=HR\partial_X$ on the line and $x_j=(vf,nf)^t-(h_j,0)^t$. Then $T(x_j),T(G_0x_j)\to0$ by the proof of Theorem \ref{linegraph}, since
$$G_0x_j=(Af'-V'f,0)^t+(v,n)^t(2vf'-h_j').$$
Moreover
$$\limsup_j\mathcal B(x_j)\le C\|f\|_{H^1},\qquad
 \limsup_j\mathcal B(G_0x_j)\le C\|f\|_{H^2}$$
by the projection bounds, the global half derivative estimate and the bounds on $d$.

For a cell apply this construction to $F_i(X)=\theta(MX-i)f(X)$. Its test is $F_i'/M$ and $\|F_i\|_{H^k}\le C_f M^{k-1/2}$ for $k=1,2$. The exact identity
$$M B_\ell(F_i'/M)=iL_\ell\mathcal F_\ell(x_j)-\mathcal F_\ell(G_0 x_j)$$
holds before any approximation. The time filter is bounded and its product with $L_\ell$ has norm at most $C\ell/T$. Apply the comparison and let $j\to\infty$ at fixed $\ell$. We obtain
$$R_i(T;G_\delta)\le C_f\varepsilon_\ell M^{-2}\big((\ell/T)^2 M+M^3\big)$$
which proves the assertion since $M\le\ell/T$.
\end{proof}

For instance an upper covariance error $O(\ell^{-1})$ in this norm gives the required little $o$ estimate for every $\beta>4/5$ below one, at $T=L$. Without a rate Theorem \ref{linegraph} still gives a cell result at some slowly increasing $M$ when the identity holds for all exterior tests. Indeed for fixed integer $M$ and $T=L=\ell/M$ there are only finitely many fixed tests and $|G_{1/M}(LE)|\le C_M/(1+\ell|E|)$. Hence $M^4\langle R_i\rangle\to0$ at that step. Increase $M$ by one once the bound stays below $1/M$ at the new step.

\subsection*{Cold incoming waves}

What would the variance estimate imply for the choice of scattering state? We examine the $2$ branches in the right reservoir. The relation between short distance scaling at a horizon and radiation goes back in particular to Fredenhagen and Haag \cite{FH}. In the impenetrable limit Giovanazzi \cite{Gio} obtained a thermal distribution from free fermions flowing over a smooth barrier. For the transmission of low frequencies in an acoustic gas see Anderson, Balbinot, Fabbri and Parentani \cite{AFB}.

Keep the limiting Gram matrices, the canonical commutators and the global $H^{1/2}$ upper bound. Here we do not assume the density decomposition, the shift bound or a rate of convergence. Define the $2$ tests by
$$T_+(a)+T_-(b)=T\left(\frac{a+b}{\sqrt2 q},\frac{q(a-b)}{\sqrt2}\right),\qquad q=\sqrt{n/c}.$$
With $\mathcal F a(\xi)=\int e^{-i\xi X}a(X)\,dX$ the cold uniform gas gives
$$\mathcal V_\pm(a)=\int_{\pm\xi>0}|\xi|\,|\mathcal F a(\xi)|^2\,\frac{d\xi}{2\pi}.$$
Indeed in the ring limit the density norm squared in mode $r\ne0$ is $|r|Z(Q)^2$ by Theorem \ref{ff}, the gap and the energy weighted sum. The current is asymptotic in norm to $(v+c\,{\rm sign}(r))$ times the density by the second moment bound on the remainder in Corollary \ref{quantitativefilter}. Since $cZ(Q)^2=\pi n$, the $2$ tests separate the signs, with surviving squared norm $2\pi|r|$. Passing from a large period in the scaled coordinate to the line gives the displayed integral by Riemann sums. This fixes the normalization at finite coupling.

Choose travel coordinates on $X>0$ by
$$y'=1/w,\qquad y(X)=G^{-1}\log X+O(X)\quad(X\downarrow0),\qquad
 u'=-1/z,\qquad u(0)=0.$$
Let the smooth cutoff $\chi_R$ vanish up to the constant right lead and be one sufficiently far along it. Take a complex packet $g_0$ with $\mathcal F g_0$ smooth of compact support in $(-\infty,0)$. The sign selects the part of the variance which vanishes in a uniform cold gas. The cold incoming hypothesis is
$$\lim_{t\to+\infty}\|T_-(\chi_R g_0(t-u))\|=0$$
for all such $g_0$. Indeed the spatial frequencies here are positive before cutting off. For the outgoing branch we study
$$\mathcal V_{\rm out}(g_0)=\lim_{t\to-\infty}\|T_+(\chi_R g_0(t+y))\|^2.$$
Both limits translate the packet to the right. They concern equal time measurements after the macroscopic limit. Exterior tests are extended by zero to the left.

\begin{samepage}
\begin{thm}\label{packets}
Assume the cold incoming hypothesis and the positive stress test for all compact exterior derivatives. The outgoing limit exists. There are constants $\omega_0,c_0>0$ such that
$$\mathcal V_{\rm out}(g_0)\ge c_0\|g_0\|_2^2$$
whenever $\mathcal F g_0$ is supported in $(-\omega_0,0)$. In particular the entire right reservoir cannot have the uniform cold covariance.

If in addition the outgoing test has the short distance limit
$$\lim_{\varepsilon\downarrow0}\|T_+(a(X/\varepsilon))\|^2=\mathcal V_+(a)
 \qquad(a\in C_c^\infty(0,\infty))$$
for complex tests, then for every negative frequency packet as above
$$\mathcal V_{\rm out}(g_0)=
 \int_{-\infty}^0\frac{|\omega|\,|\mathcal F g_0(\omega)|^2}
 {|\beta(\omega)|^2(e^{2\pi|\omega|/G}-1)}\,\frac{d\omega}{2\pi}$$
where $|\beta|$ is the incident modulus of Lemma \ref{window}, extended evenly to negative frequencies.
\end{thm}
\end{samepage}

\begin{proof}
First the positive test implies invariance of the limiting covariance for the acoustic equation on exterior test columns. Indeed
$$iL_\ell\mathcal F_\ell(x)=\mathcal F_\ell(G_0x)+B_\ell((x_2/n)')$$
by the conservation laws. For the error paired with the current we cannot assume that $L_\ell J_\ell$ is bounded. We therefore use the integrated equation.

Let $x(s)$ solve $\partial_s x=G_0x$ starting with compact exterior data. On bounded time intervals $s\ge0$ the support stays in the open exterior by the characteristic bounds of Theorem \ref{causal}. Differentiate $e^{-isL_\ell}\mathcal F_\ell(x(s))$ on bounded spectral intervals. The resulting integral is, up to sign,
$$\int_0^t e^{-isL_\ell} B_\ell((x_2(s)/n)')\,ds.$$
It tends to zero in norm. Indeed put $b(s)=(x_2(s)/n)'$ and $U_\ell(b)=(1+|L_\ell|)^{-1}B_\ell(b)$. The norms of $U_\ell(b(s))$ and $U_\ell(\dot b(s))$ tend to zero uniformly on this time interval by uniform boundedness on smooth primitives of fixed compact support. Here the smeared weighted vectors are taken as continuous maps on the test space. For the factor $|L_\ell|$ integrate by parts once, using the bounded sign operator. This controls the endpoints as well and permits removal of the spectral cutoff. Hence $\|T(x(t))\|=\|T(x(0))\|$. Differentiation gives $Re\,\langle T(G_0x),T(x)\rangle=0$ on compact exterior columns.

In the $2$ test coordinates the evolution reads
$$\partial_t a=w(a'-lb),\qquad \partial_t b=z(b'-la),\qquad l=q'/q$$
by direct substitution. For a real frequency solve
$$p'=l e^{-i\omega(y+u)}s,\qquad s'=l e^{i\omega(y+u)}p,\qquad
 (p,s)(0)=(1,0).$$
The integral equations have a unique solution by iteration, with $|p|^2-|s|^2=1$. Denote the constant values in the right lead by $P(\omega),S(\omega)$. The transfer matrix preserves the form $\mathrm{diag}(1,-1)$, so its $2$ diagonal entries have equal modulus. Its second column corresponds to the regular solution of Lemma \ref{window} after removal of the travel phases, hence $|P|=|\beta|$. In particular $1\le|P|\le\exp(\int_0^\infty |l|)$. At zero frequency $P(0)=\cosh(\log(q_R/q_h))$.

Put $\mathcal F F=\mathcal F g_0/P$ and $\mathcal F B=S\,\mathcal F F$. Superpose $\left(e^{i\omega(t+y)}p(X,\omega),\ e^{i\omega(t-u)}s(X,\omega)\right)$ against $\mathcal F F(\omega)\,d\omega/(2\pi)$ to obtain $a^*(t,X),b^*(t,X)$. On the right these functions are $g_0(t+y),B(t-u)$. At zero the leading term of the first is $F(t+y)$, and the second tends to zero.

We detail the endpoint estimates. Derivatives of any fixed order $j$ in $\omega$ of $p-1,s$ are $O_j(X(1+|\log X|)^j)$ near zero by the integral equations, uniformly on bounded frequency intervals. Their spatial derivatives lose at most the factor $X$. On an annulus $X\asymp d$ near zero, integration by parts in frequency therefore bounds the remainders after subtracting $(F(t+y),0)$, including one derivative in $X/d$, by
$$C_N d(1+|\log d|)^N
 \left((1+|t+G^{-1}\log d|)^{-N}+(1+|t|)^{-N}\right)$$
for every $N$. The same bounds hold after one time derivative. For $F(t+y)$ alone the bound is $C_N(1+|t+G^{-1}\log d|)^{-N}$.

A smooth cutoff to each such annulus gives an $H^{1/2}$ norm bounded by a constant times these bounds by scaling. They are summable over dyadic annuli for fixed $t$ and $N>1$. Cutting off at zero in the differentiated equation also costs $o(1)$ in this norm. For the first component the derivative of the cutoff costs $1/d$, canceled by $w=O(d)$. For the second use
$$b^*(t,X)=\int_0^X l(Y)\, a^*(t-u(X)+u(Y),Y)\,dY$$
from the second integral equation. At bounded $t$, the integrand and its time derivative tend uniformly to zero as $X\to0$, so $b^*=o(d)$ on the annulus and differentiation gives $(b^*)'=o(1)$. The cutoff at infinity is harmless by rapid decay in the lead. Thus the infinitesimal invariance extends to this packet by cutoff, and $\|T_+(a^*)+T_-(b^*)\|$ is constant.

Take a smooth cutoff $\chi_h$ equal to one near zero and supported below the right lead. As $t\to-\infty$ the packet differs from $(\chi_R g_0(t+y),0)$ by $o(1)$ in $H^{1/2}$. As $t\to+\infty$ it differs from
$$(a_t,\chi_R B(t-u)),\qquad a_t={\bf1}_{X>0}\chi_h(X)F(t+y(X))$$
by $o(1)$ in the same norm. Indeed use dominated convergence in the summable remainder bounds, rapid decay on fixed interior intervals and the exact waves on the right. The incoming term has vanishing fluctuation norm by hypothesis. This proves existence of the outgoing limit and
$$\mathcal V_{\rm out}(g_0)=\lim_{t\to+\infty}\|T_+(a_t)\|^2.$$

To bound it below use the commutator with an arbitrary real plus test across zero. Indeed on this branch the equal time calculation of Theorem \ref{graph} gives $\|T_+(a)\|^2-\|T_+(\bar a)\|^2=\langle -i\partial_X a,a\rangle$ since the terms involving $q'$ cancel. By polarization and duality the global bound gives
$$\|a_t'\|_{H^{-1/2}}^2\le C\big(\|T_+(a_t)\|^2+\|T_+(\bar a_t)\|^2\big)$$
by applying it to the real and imaginary parts. The left hand side bounds $c_1\|a_t\|_{\dot H^{1/2}}^2-C\|a_t\|_2^2$ from below with $c_1>0$. In the double integral for the homogeneous norm keep only pairs on opposite sides. Since $a_t$ vanishes on the left this gives a positive constant times
$$\int_0^\infty |a_t(X)|^2\,\frac{dX}{X}\longrightarrow G\|F\|_2^2$$
by changing variables to $t+y$, while $\|a_t\|_2\to0$. On the other hand the commutator gives
$$\|T_+(\bar a_t)\|^2-\|T_+(a_t)\|^2
 \longrightarrow\int|\omega||\mathcal F F(\omega)|^2\,\frac{d\omega}{2\pi}$$
by the same change of variables in $\langle -i\partial_X a_t,a_t\rangle$ and the negative frequency support. The difference is at most $\omega_0\|F\|_2^2$ in the limit. Choose $\omega_0$ small and use the upper bound on $|P|$. This proves the first assertion.

Finally put $\varepsilon=e^{-Gt}$ and $a(X)={\bf1}_{X>0}F(G^{-1}\log X)$. On each compact subinterval of $X>0$ we have $a_t(\varepsilon X)\to a(X)$ smoothly. Truncation in $\log X$ gives arbitrarily small tails in the homogeneous half derivative norm uniformly for large $t$, by the annulus bounds for $F$. In the original variable the ordinary $L^2$ tails vanish as well. Thus the short distance hypothesis gives $\mathcal V_{\rm out}(g_0)=\mathcal V_+(a)$ by first using compact truncations.

For $\xi>0$, Laplace transformation gives
$$\mathcal F(a')(\xi)=\int \mathcal F F(\omega)
 \Gamma(1+i\omega/G)e^{\pi\omega/(2G)}\xi^{-i\omega/G}\,\frac{d\omega}{2\pi}.$$
Indeed use $s=\varepsilon_1+i\xi$ with $\varepsilon_1>0$ in $s\int_0^\infty e^{-sX}a(X)\,dX$ and then let $\varepsilon_1$ decrease to zero, using $a'\in L^1$. Integrate the squared modulus against $d\xi/(2\pi\xi)$. Plancherel in $(\log\xi)/G$ and $|\Gamma(1+ir)|^2=\pi r/\sinh(\pi r)$ give the multiplier $\omega/(1-e^{-2\pi\omega/G})$. Substituting $\mathcal F F=\mathcal F g_0/P$ proves the formula.
\end{proof}

Thus one cannot impose the cold covariance on both branches of the right reservoir. The exact law here uses a scaling limit of the macroscopic covariance at the crossing. It concerns spontaneous fluctuations with the drive off.

For a rubidium example take the tight tube of \cite{VI}, with $Q_h=1$ in gas units and $\gamma_h\simeq1.7254$. Use the exterior with final Mach number $1/2$ defined for $x=GX/c_h\ge0$ by
$$\log(nc/J)=\int_0^x h(t/d)\,dt,\qquad
 h(s)=\exp(-s^2/(1-s^2))\quad(0\le s<1)$$
where $h=0$ from $1$ on and $d=\log(2)/\int_0^1h$. Put $\nu=|\omega|/G$ and $\mathcal T=|\beta|^{-2}$. The conditional variance multiplier divided by $G$ is $D=\mathcal T\nu/(e^{2\pi\nu}-1)$. We obtain
$$\begin{array}{c|ccccc}
 \nu&0&0.125&0.25&0.5&1\\ \hline
 \mathcal T&0.990366&0.990579&0.991177&0.993081&0.996793\\
 D&0.157622&0.103766&0.065030&0.022427&0.001865
\end{array}$$
using continuity at zero. At $\nu=1/2$ this gives reflection $0.0069194$ as in the acoustic calculation of \cite{VI}. The number $0.022427$ weights an undriven packet. It has a different normalization and meaning from the driven power ratio $e^{-\pi}$.

The program \texttt{packets.py} uses Gauss-Legendre dressing, interpolation in $\log(nc/J)$ and fourth order integration in $\log x$ from $-30$ to $\log d$. Orders and step counts $(48,4096),(80,8192)$ give the same displayed digits. It checks the Mellin normalization on Gaussian packets by the half derivative integral across both sides.

\subsection*{The short distance limit from equal time data}

For the Schwarzschild geometry Dappiaggi, Moretti and Pinamonti \cite{DMP} constructed the Unruh state. Gralla, Mizuno and Salamat \cite{GMS} assume Hadamard regularity at the horizon in their late time universality result. Here we deduce the short distance covariance from equal time conditions and cold incoming waves. Our conclusion concerns second moments only.

\begin{samepage}
\begin{thm}\label{automatic}
Assume the hypotheses of Theorem \ref{linegraph} on the whole line, including the microscopic laws and the stationary profile there. Suppose the equal time identity for $Y_f,Z_f$ holds for every real $f\in C_c^\infty(\mathbb R)$ against all densities. Under the cold incoming hypothesis of Theorem \ref{packets} we have
$$\lim_{\varepsilon\downarrow0}\|T_+(a(X/\varepsilon))\|^2=\mathcal V_+(a)
 \qquad(a\in C_c^\infty(\mathbb R))$$
for complex tests. In particular the transmitted Planck law of Theorem \ref{packets} holds for every negative frequency packet in that theorem.
\end{thm}
\end{samepage}

\begin{proof}
Theorem \ref{linegraph} gives the positive stress test for all compactly supported smooth derivatives. The integrated argument of Theorem \ref{packets} gives infinitesimal invariance on the whole line, since the acoustic evolution preserves compact support for bounded times. Polarization and cutoff give
$$\langle T(G_0x),T(p)\rangle+\langle T(x),T(G_0p)\rangle=0$$
also for Schwartz columns.

We first follow an incoming packet through the crossing. Write $b_\varepsilon(X)=b(X/\varepsilon)$ with $\mathcal F b$ smooth of compact support in $(0,\infty)$. Extend $u'=-1/z$ to the whole line with $u(0)=0$. Let $B'=b$ with $B$ Schwartz, $\delta=\varepsilon u'(0)$ and
$$s=(u(X)-t)/\delta,\qquad
 b^*(t,X)=b(s),\qquad a^*(t,X)=\delta C(X) B(s),\qquad
 C=\frac{wl}{1+wu'}.$$
The denominator is $(z-w)/z>0$. Subtracting the right hand sides of the branch equations from the time derivatives gives $-\delta w C' B(s),~\delta zl C B(s).$ The integral over $t\ge0$ of their $H^{1/2}$ norms is $O_b(\varepsilon)$. The coefficients have fixed compact support. On bounded time intervals use scaling and the smooth change of variable $u$ with derivative bounded above and below by positive constants. Beyond the range of $u$ on this support by at least one, rapid decay gives the estimate even with one derivative.

By infinitesimal invariance the change of the fluctuation norm is bounded by a constant times this integral. At fixed $\varepsilon$ the norm tends to zero as $t\to\infty$ by cold incoming applied to $g_0(t)=b(-t/\delta)$, since the terms outside the right lead tend to zero in $H^{1/2}$. Initially $a^*$ and $b^*-b_\varepsilon$ are $O_b(\varepsilon)$ in this norm by Taylor expansion after rescaling, using rapid decay also for the first derivative. Thus
$\|T_-(b_\varepsilon)\|=O_b(\varepsilon).$

Now let $\mathcal F a$ be smooth of compact support in $(-\infty,0)$ and put $Y=T_+(a_\varepsilon)=T(x_\varepsilon)$. Both $x_\varepsilon$ and $G_0x_\varepsilon$ are bounded in $H^{1/2}$ since $w(0)=0$. Hence
$$|\langle Y,T(G_0p)\rangle|\le C_a\|p\|_{H^{1/2}}.$$
By completeness choose complex density tests $k_\varepsilon$ with $N(k_\varepsilon)-Y=o(1)$. For $r_\varepsilon=x_\varepsilon-(k_\varepsilon,0)^t$ the fluctuations of the real and imaginary parts are separately bounded since real density pairings are real. In the squared norm of $T(S_t r_\varepsilon)$ the mixed term is exactly translation invariant by the canonical commutators. The real shift bound therefore gives
$$\|T(S_t r_\varepsilon)\|^2\le\|T(r_\varepsilon)\|^2+C_a|t|$$
for small $|t|$.

Apply the Fourier multiplier $P_\varepsilon$ with symbol $\phi(\varepsilon\xi)$, where $\phi$ is smooth of compact support in $(-\infty,0)$ and one on the support of $\mathcal F a$. Averaging translates against its rescaled Schwartz kernel gives $T(P_\varepsilon r_\varepsilon)=o(1)$. For the tails use
$$\|N(S_t k)-N(k)\|\le C(1+|t|)\|k'\|_{H^{-1/2}}
 \le C'(1+|t|)\|N(k)\|$$
by Fourier transformation and the commutator. Freezing $q$ at zero in $x_\varepsilon$ costs $O_a(\varepsilon)$ in $H^{1/2}$. Thus $h_\varepsilon=P_\varepsilon k_\varepsilon$ satisfies
$$N(h_\varepsilon)=Y+o(1),\qquad
 \|h_\varepsilon\|_{H^{1/2}}\le C_a,\qquad
 \varepsilon\,{\rm supp}\,\mathcal F h_\varepsilon\subset{\rm supp}\,\phi.$$
The norm bound follows from the estimate on $k_\varepsilon'$ since the band stays away from zero after rescaling.

We localize the pairing with $Y$. For any $h$ with these norm and frequency bounds, its Schwartz primitive $p$ satisfies $\|p\|_2=O(\varepsilon^{3/2})$, $\|p'\|_2=O(\varepsilon^{1/2})$. If $\varepsilon\le d\le1$ and $\|m\|_\infty\le C/d$, $\|m'\|_\infty\le C/d^2$, interpolation gives $\|mp\|_{H^{1/2}}\le C'\varepsilon/d$.

Write $B_0=HR$, so $G_0=B_0\partial_X$. Take $e_1=(1,0)^t$, $\rho=1-\chi(X/d)$ with $\chi$ smooth of compact support and one near zero, and $m=B_0^{-1}e_1\rho$, extended by zero near the crossing. Both $m$ and $B_0m'=e_1\rho'-B_0'm$ satisfy the multiplier bounds since the only zero of $w$ is simple. Using $G_0(mp)=e_1\rho h+B_0m'p$ we obtain $|\langle Y,N(\rho h)\rangle|\le C_a\varepsilon/d.$ Likewise take $m=e_-/z$ with $e_-=(1/q,-q)^t/\sqrt2$. Since $B_0e_-=ze_-$ and $z$ stays away from zero, the same argument gives
$$|\langle Y,T_-(h)\rangle|\le C_a\varepsilon$$
for any fixed compact frequency band away from zero after rescaling, with the constant depending on the band and the norm bound.

Let $\mathcal F b$ now be smooth of compact support in $(-\infty,0)$. We have $\langle N(h_\varepsilon),T_-(b_\varepsilon)\rangle=o(1)$ by the last estimate, and $\langle T_-(\bar b_\varepsilon),N(\bar h_\varepsilon)\rangle=o(1)$ by the incoming estimate. Subtracting by the canonical commutator gives, with $H_\varepsilon(X)=h_\varepsilon(\varepsilon X)$,
$$\int q(\varepsilon X)\overline{H_\varepsilon'(X)}\,b(X)\,dX\longrightarrow0.$$
The $H_\varepsilon$ have a fixed compact negative frequency band and are bounded in every $H^j$. Since $q(\varepsilon X)b(X)\to q(0)b(X)$ in $L^2$, we get $H_\varepsilon\rightharpoonup0$ in $L^2$. Thus $\chi(X/r)H_\varepsilon\to0$ in $H^{1/2}$ by compactness for each fixed $r\ge1$. Scaling back and taking $d=r\varepsilon$ in the localization estimate gives $\limsup_{\varepsilon\downarrow0}\|Y\|^2\le C_a/r.$ Let $r\to\infty$. The plus commutator determines the positive frequency norm and Cauchy-Schwarz removes the cross term. Approximation in $H^{1/2}$ by smooth Fourier cutoffs away from zero finishes the proof since rescaling by $\varepsilon\le1$ does not increase this norm. Apply Theorem \ref{packets} for the outgoing law.
\end{proof}

Propagation and localization use both sides. For an example at the level of limiting fields take constant $q$, as for $c=\pi n$ in the impenetrable gas.

\begin{samepage}
\begin{prop}\label{example}
For $l=0$ the transonic profile above admits a limiting covariance satisfying the static and incoming conditions of Theorem \ref{automatic}, with $|\beta|=1$.
\end{prop}
\end{samepage}

\begin{proof}
Extend $u$ as above and put
$$U(X)=X\exp\int_0^X\left(\frac G{w(s)}-\frac1s\right)ds.$$
The integrand is smooth at zero. Both coordinates are increasing diffeomorphisms of the line, with $wU'=GU$ and $zu'=-1$. Take the orthogonal sum
$$T_+(a)+T_-(b)=\big(P_+(a\circ U^{-1}),P_-(b\circ u^{-1})\big)$$
where $P_\pm$ retain the indicated frequencies in $\dot H^{1/2}$ modulo constants, with squared norm $\mathcal V_++\mathcal V_-$. By change of variable
$$\|T(x)\|^2-\|T(\bar x)\|^2=-i\int(\bar a a'-\bar b b')\,dX=\langle Dx,x\rangle.$$
Polarization gives the canonical commutators. The acoustic evolution acts by dilation and translation, preserving both norms. Differentiating the pairings gives the equal time identities. In $u$ the incoming packet before cutoff has positive frequencies only and the removed tail tends to zero in $H^1$ as $t\to+\infty$.

For $p=U,u$ put $M=\sup|p''/p'|<\infty$ since $U''/U'=(G-w')/w$. The difference kernel $W_p=p'(X)p'(Y)/(p(X)-p(Y))^2$ is bounded by $C|X-Y|^{-2}$ for $|X-Y|\le1$ by comparison of derivatives. Elsewhere its integral in $Y$ equals $\sum_\pm p'(X)/|p(X\pm1)-p(X)|\le C$. This gives the global bound. Also $|(\partial_X+\partial_Y)\log W_p|\le4M$ by the mean value theorem, giving the shift bound since $q$ is constant and each projection halves the squared norm on real tests.

For completeness let $(F,H)$ in these frequency spaces be orthogonal to all densities. Since $a=b=qh/\sqrt2$ for $N(h)$ and $-i\partial$ has symbol $\xi$, we get $\int\overline{(F\circ U-H\circ u)}\,h'\,dX=0$. Choose constants so both pullbacks equal $f$. Project its values onto the disk of radius $m$. The truncations $f_m$ converge in both homogeneous norms by dominated convergence in the difference integrals.

For smooth $\chi$ equal to one on $[-1,1]$ and zero outside $[-2,2]$ put
$$\rho_j(X)=j^{-1}\sum_{k=1}^j\chi(2^{-k}U(X)).$$
Its homogeneous norm in $U$ is bounded by dilation invariance. In $u$ the support has length $O(j)$ by exponential growth of $|U|$ at both ends. The derivative is $O(1/j)$ by disjoint derivative supports and bounded $U'/U$ there. Interpolation gives the bound in $u$.

Thus $\rho_j f_m$ is bounded in both spaces for fixed $m$ by the difference integrals. It converges weakly to $f_m$ since distributional derivatives identify limits modulo constants. These compact products admit smooth approximation in both norms by local bi-Lipschitz equivalence and mollification. Taking $j$ and then $m$ to infinity puts $(F,H)$ in the closed complex density span. Hence $(F,H)=0$.

Finally $U^{-1}(\varepsilon X)/\varepsilon\to X$ smoothly on compact sets, giving the short distance limit by dilation invariance. The packet calculation of Theorem \ref{packets} now applies directly from acoustic invariance, with $P(\omega)=1$ since $l=0$.
\end{proof}

This construction concerns the acoustic fields. It does not construct an incoming state of the microscopic gas. For $G=1$ and $w=\tanh X$ near the crossing, the program \texttt{covariance.py} checks the equal time identity across zero. For unit packets centered at $-0.5,-1,-1.5$ it gives outgoing variances $0.026551,0.002374,0.000159$ at delay $384$, agreeing with direct Planck integration.

\section{Mixtures and real frequencies}

Take stationary states $\omega_\ell$ satisfying momentum balance with density and current tending to $n,nv$ in distributions on the exterior. Write $\widehat B_\ell(b)$ for the uncentered observable in Proposition \ref{measure}. For real smooth compact exterior tests of integral zero put $m_b=\int b(P(n)-nc^2)\,dX$.

\begin{samepage}
\begin{thm}\label{obstruction}
For nonconstant exterior density some $b$ has $m_b\ne0$. For fixed $\kappa>0$ and large $\ell$ put
$$\widetilde\omega_\ell=(1-p_\ell)\omega_\ell+p_\ell\omega_{\rm vac},\qquad p_\ell=\kappa/\ell^2,$$
where $\omega_{\rm vac}$ is the vacuum. This preserves the limiting density, current and expectations of bounded local observables. Bounded integrated density variances remain bounded on fixed exterior tests. Yet
$$\liminf_{\ell\to\infty}\int\frac{d\widetilde\mu_{\ell,b}(E)}{(1+\ell|E|)^2}
 \ge\kappa|m_b|^2>0$$
even if the original family passes the test.
\end{thm}
\end{samepage}

\begin{proof}
The mean flux satisfies $\Pi_\ell'=-n_\ell V'\to -nV'=(nv^2+P(n))'$. Testing with a compact primitive of $b$ and subtracting the density and current terms gives $\ell^{-1}\omega_\ell(\widehat B_\ell(b))\to m_b$. Since $(P(n)-nc^2)'=-2\alpha c^2n'$, take the primitive positive on a small interval with $n'\ne0$ and zero elsewhere.

The covariance of the conditional means contributes an atom at zero,
$$d\widetilde\mu_{\ell,b}
 =(1-p_\ell)d\mu_{\ell,b}
 +p_\ell(1-p_\ell)|\omega_\ell(\widehat B_\ell(b))|^2\,d\delta_0$$
since $\widehat B_\ell(b)$ kills the vacuum. The atom proves the estimate. For density it stays bounded since the mean is $O(\ell)$. Expectations on the unit ball change by at most $2p_\ell$.
\end{proof}

This is a counterexample over mixtures, conditional on a starting stationary flow. It leaves open the case of a pure incoming state or a fixed particle sector.

\begin{samepage}
\begin{cor}
The perturbation in Theorem \ref{obstruction} leaves the coherent power ratio exactly unchanged whenever the $2$ readings exist and the denominator is nonzero.
\end{cor}
\end{samepage}

\begin{proof}
The vacuum has zero retarded density response. Both complex readings are multiplied by $1-p_\ell$ by linearity in the state.
\end{proof}

The atom disappears in fixed time covariances divided by $\ell$. At constant density $m_b=0$ for all tests of integral zero.

The same obstruction occurs on the cells. Let $d_\ell(X)$ be the mean uncentered local defect at $\ell X$ before mixing. Suppose $d_\ell'\to d'$ locally uniformly on the exterior, where $d=P(n)-nc^2$. This is stronger than the distributional hypothesis above.

\begin{samepage}
\begin{prop}\label{sharp}
For the cells and filter of Theorem \ref{short}, writing $R_i=R_i(T;G_\delta)$, we have
$$\lim_{\ell\to\infty}M^4\left\langle\widetilde R_i-(1-p_\ell)R_i\right\rangle
 =\kappa\int |f(X)d'(X)|^2\,dX.$$
\end{prop}
\end{samepage}

\begin{proof}
Integrating by parts with $y=x/L$, the cell mean before centering is
$$-\frac L M\int\theta(y-i)f(y/M)d_\ell'(y/M)\,dy
 =-\frac L M\big(f(i/M)d'(i/M)+o(1)\big)$$
uniformly since $\int\theta=1$. The variance of the conditional means multiplies its square by $p_\ell(1-p_\ell)$ since $G_\delta(0)=1$. Use $p_\ell=\kappa/(ML)^2$ and take the Riemann sum.
\end{proof}

If $\kappa>0$, $m_b\ne0$ and the original family passes the comparison, the mixture has excess of order $M^{-4}$ since $\langle R_i^0\rangle=o(M^{-4})$. Thus a bound of order $M^{-4}$ would not suffice. The program \texttt{cells.py} checks the limit $3\pi^2/2$ on the circle with $f(X)=\cos(2\pi X)$, $d(X)=\sin(2\pi X)$ and $\kappa=1$.

One can remove the variance of the means by the skew information of Wigner and Yanase \cite{WY}. In a common eigenbasis for a pure point Hamiltonian and stationary density matrix $\rho$, with eigenvalues $E_i,p_i$, put
$$d\nu_{\ell,b}(E)=\frac12\sum_{i,j}(\sqrt{p_i}-\sqrt{p_j})^2 |B_{ij}|^2\,d\delta_{E_i-E_j}(E)$$
for the uncentered stress matrix $B$.

\begin{samepage}
\begin{prop}\label{skew}
Proposition \ref{measure} holds with $\nu_{\ell,b}$ replacing $\mu_{\ell,b}$ under the same spectral truncation assumptions. The weighted integral can only decrease, with equality for pure states. Mixing a state in positive particle sectors with the vacuum of probability $p$ multiplies the new test by $1-p$.
\end{prop}
\end{samepage}

\begin{proof}
Factor $p_i-p_j$ in the commutator with centered density $N$. Apply Cauchy-Schwarz as in Proposition \ref{measure} using
$$\sum_{i,j}(\sqrt{p_i}+\sqrt{p_j})^2 |N_{ji}|^2\le2\,{\rm Tr}\big(\rho(N^*N+NN^*)\big).$$
For comparison center $B$, use $(\sqrt{p_i}-\sqrt{p_j})^2\le p_i+p_j$ and evenness of the weight. For a pure state the occupied diagonal element vanishes. The last assertion follows by number conservation.
\end{proof}

Theorem \ref{short} with the skew measures gives retarded control under the drive variance bound. Apply the triangle inequality to the filtered cell matrices with entries $(\sqrt{p_j}-\sqrt{p_k})G_\delta(T(E_j-E_k))(B_i)_{jk}/\sqrt2$. Their squared Hilbert-Schmidt norms give the new variances, unchanged on pure rings.

\subsection*{The real frequency limit}

Fix the detector of Lemma \ref{window} at frequency $\omega$. Write $K_\ell(t)=\mathcal A[\rho_\ell(\cdot,t)]$ and $K_E(t)$ for the corresponding acoustic reading. For $\eta>0$ put
$$A_\ell(\eta)=\int_0^\infty e^{(i\omega-\eta)t}K_\ell(t)\,dt$$
and use $A_\ell(0+)$ for its right limit when this exists.

\begin{samepage}
\begin{thm}\label{tail}
Assume the hypotheses of Theorem \ref{causal} and bounded centered variances for the real and imaginary parts of the integrated density tests of the drive and detector. Then
$$\lim_{\eta\downarrow0}\lim_{\ell\to\infty} A_\ell(\eta)=\mathcal A_E[F]$$
for each fixed $k,\omega>0$. If the boundary values exist and satisfy
$$\lim_{\eta\downarrow0}\limsup_{\ell\to\infty}
 |A_\ell(0+)-A_\ell(\eta)|=0$$
the limits may be reversed. Under these assumptions for both drives at every fixed $k$, the power ratio in Question 12.4 of \cite{VI} is $e^{-2\pi\omega/G}$ in the prescribed iterated limit.
\end{thm}
\end{samepage}

\begin{proof}
Stationarity and Cauchy-Schwarz bound $K_\ell(t)$ uniformly, so at fixed $\eta$ the tail after $T$ is bounded by $Ce^{-\eta T}/\eta$. Theorem \ref{causal} with smooth time cutoffs gives the acoustic transform in the limit.

To identify this transform put $\delta v=(I-v\rho)/n$ for the acoustic impulse. For $t>0$ the linear equations give
$$\frac{d}{dt}\int\frac12\left(n|\delta v|^2+\frac{c^2}n|\rho|^2\right)dX
 =-\int v'\left(n|\delta v|^2+\alpha\frac{c^2}n|\rho|^2\right)dX\le0$$
by integration by parts, using $(nv)'=0$. Thus the damped transform is square integrable in space. Its equations have frequency $\omega+i\eta$. In the right lead square integrability eliminates the growing incoming solution. At zero the second homogeneous solution has density of order $X^{-1-\eta/G}$ in modulus, also excluded. Indeed the determinant against the regular column is a constant times $X^{i(\omega+i\eta)/G}e^{i(\omega+i\eta)b}$, whereas $|W|\le CX(|I|+|\rho|)$.

The regular column and regular particular solution depend continuously on $\eta$ at zero by the integral equation, since $|t^{-i(\omega+i\eta)/G}|\le1$ for $0<t<1$. The incident coefficient of the regular column is nonzero at $\eta=0$ and hence remains so for small $\eta$. Cancellation of the incoming wave therefore gives the acoustic reading in the limit. The second assertion follows by the triangle inequality and the endpoint calculation in Corollary \ref{factor}.
\end{proof}

A sufficient detector test for the second limit is
$$\lim_{T\to\infty}\limsup_{\ell\to\infty}\sup_{S\ge T}
 \left|\int_T^S e^{i\omega t} K_\ell(t)\,dt\right|=0$$
by integration by parts on the tail and bounded convergence on fixed intervals. Alternatively write $K_\ell(t)=\int e^{-i\lambda t}\,d\sigma_\ell(\lambda)$ for $t>0$. The spectral theorem applied to both orders of the commutator gives uniformly bounded total variation by the variance assumptions.

\begin{samepage}
\begin{prop}
Suppose for some $r>0$ the measures on $|\lambda-\omega|<r$ have densities $s_\ell$ with bounded $s_\ell(\omega)$ and
$$|s_\ell(\omega+x)-s_\ell(\omega)|\le m(|x|),\qquad
 \int_0^r m(t)\frac{dt}{t}<\infty$$
for a common modulus $m$. Then the boundary values and the interchange condition of Theorem \ref{tail} hold at $\omega$.
\end{prop}
\end{samepage}

\begin{proof}
Integrate $(\eta+ix)^{-1}$ with $x=\lambda-\omega$. The constant part on $(-r,r)$ gives $2s_\ell(\omega)\arctan(r/\eta)$. For the remainder the change on setting $\eta=0$ is bounded by
$$2\int_0^r\frac{m(t)}t\min(1,\eta/t)\,dt$$
which tends to zero by dominated convergence. The part outside the interval costs at most $\eta\|\sigma_\ell\|/r^2$.
\end{proof}

To see the tail issue take $K_\ell(t)=b(t-T_\ell)$ with $b$ smooth supported in $(0,1)$ and $T_\ell\to\infty$. The signal vanishes on fixed intervals and the damped transforms tend to zero. Yet the real frequency modulus $|\int e^{i\omega t}b(t)\,dt|$ can be positive. This example is only about interchanging limits.

\begin{samepage}
\begin{question}
For a stationary scattering state with cold incoming data, can one prove vanishing of the spatial derivative of the exterior retarded stress defect on bounded time intervals and control of the oscillatory tail at one detector, at fixed finite coupling?
\end{question}
\end{samepage}

Theorems \ref{short} and \ref{linecells} reduce the first problem to comparisons of variances. For undriven radiation Theorem \ref{automatic} gives a separate route via the whole line identity.

\end{document}